\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathrsfs,mathtools}
\usepackage{booktabs,microtype,placeins}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[hidelinks]{hyperref}
\mathtoolsset{showonlyrefs}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}

\theoremstyle{definition}
\newtheorem{example}[lemma]{Example}

\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}

\newcommand{\trdeg}{\operatorname{trdeg}}

\newcommand{\xx}{\mathbf x}
\newcommand{\XX}{\mathbf X}
\newcommand{\YY}{\mathbf Y}
\newcommand{\multi}{\mathbf a}
\newcommand{\EE}{\mathbf E}
\newcommand{\NN}{\operatorname{N}}

\newcommand{\Fq}{\mathbb F_q}
\newcommand{\OB}{\mathcal O}
\newcommand{\eps}{\varepsilon}

\def\bbC{\mathbb{C}}

\def\bbF{\mathbb{F}}

\def\bbN{\mathbb{N}}

\def\bbQ{\mathbb{Q}}

\def\bbZ{\mathbb{Z}}

\title{Algebraic Independence of Carlitz Factorial Series and the Carlitz Period}
\author{Aleksandar Todorov\\
\small Faculty of Science and Engineering, University of Groningen\\
\small Broerstraat 5, Groningen, 9712 CP, the Netherlands\\
\small \href{mailto:atodorov.rs@gmail.com}{atodorov.rs@gmail.com}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let $q$ be a prime power, let $\bbF_q$ be the finite field with $q$ elements, and let $k=\bbF_q(\theta)$ be the rational function field in an indeterminate $\theta$. We develop a general theory for studying the algebraic independence of Carlitz factorial series. In particular, we establish a necessary and sufficient criterion for algebraic independence in terms of the linear independence of associated sequences and prove that the Carlitz period is transcendental over the field generated by all such series values over the algebraic closure of $k$. As a direct consequence, we establish the algebraic independence of the Carlitz exponential value $e_C(1)$ and the Carlitz period $\widetilde{\pi}$ for every prime power $q$, including the case $q=2$ left open by Denis. More generally, we establish joint algebraic independence of the Carlitz period, exponential values at linearly independent algebraic arguments and their coefficient hyperderivatives of arbitrary order. These results establish new cases of the Denis-Schanuel conjecture and prove its derivative strengthening for algebraic arguments, extending the predicted algebraic independence to derivatives of arbitrary order. All results are formalized and verified in the Lean~4 proof assistant.
\end{abstract}

\noindent\textbf{Keywords.} Carlitz exponential, Carlitz period,
algebraic independence, transcendence theory,
function field arithmetic, hyperderivatives

\section{Introduction}\label{sec:introduction}
Two of the most familiar transcendental numbers are $e$ and $\pi$, whose transcendence was established by Hermite in 1873 and Lindemann in 1882, respectively \cite{hermite1873,lindemann1882}. Their algebraic independence is a special case of Schanuel's conjecture \citep{lang1966, ax_on_schanuels}, which predicts that for every integer \(n \geq 1\) and every family of $\bbQ$-linearly independent complex numbers $z_1,\ldots,z_n$,
\begin{equation*}
    \trdeg_{\bbQ}
    \bbQ(z_1,\ldots,z_n,\exp(z_1),\ldots,\exp(z_n))
    \geq n,
\end{equation*}
where $\trdeg_F E$ denotes the transcendence degree of a field extension $E/F$, namely the cardinality of a transcendence basis of $E$ over $F$.

There is an analogous theory over function fields of positive characteristic, in which the classical exponential function is replaced by the Carlitz exponential \cite{carlitz1935,goss1996}. Let $q$ be a power of a prime $p$, let $\bbF_q$ be the finite field with $q$ elements, and let $A=\bbF_q[\theta]$ and $k=\bbF_q(\theta)$ be the polynomial ring and rational function field in an indeterminate $\theta$, respectively. We equip $k$ with the absolute value $|\cdot|_\infty$ normalized by $|\theta|_\infty=q$. We denote by $k_\infty=\bbF_q((\theta^{-1}))$ the completion of $k$ with respect to this absolute value, by $\bbC_\infty$ the completion of an algebraic closure of $k_\infty$, and by $\overline{k}$ the algebraic closure of $k$ inside $\bbC_\infty$.
The Carlitz exponential $e_C\colon\bbC_\infty\to\bbC_\infty$ is defined by
\begin{equation*}
    e_C(z)=\sum_{h=0}^{\infty}
    \frac{z^{q^h}}{D_h},
\end{equation*}
where the Carlitz factorials $D_h\in A$ are given by $D_0=1$ and
\begin{equation*}
    D_h=\prod_{j=0}^{h-1}
    (\theta^{q^h}-\theta^{q^j}),
    \qquad h\geq 1.
\end{equation*}
The kernel of $e_C$ is a free $A$-module of rank one. A generator $\widetilde{\pi}\in\bbC_\infty$ of this module is called a Carlitz period and is determined up to multiplication by a nonzero element of $\bbF_q$. Fixing a $(q-1)$-st root $\rho\in\overline{k}$ of $-\theta$, we may choose the period
\begin{equation*}
    \widetilde{\pi}
    =
    \theta\rho
    \prod_{h=1}^{\infty}
    \left(1-\theta^{1-q^h}\right)^{-1}
\end{equation*}
(see \cite{goss1996,pellarin2017}). The elements $e_C(1)$ and $\widetilde{\pi}$ are thus the respective function field analogues of $e$ and $2\pi i$.

In 1995, Denis proposed a positive characteristic analogue of Schanuel's conjecture \cite{denis1995}. In its formulation for the Carlitz exponential \cite[Conjecture~2.1]{pellarin2017}, it asserts that for every integer $t\geq 1$ and every family of $k$-linearly independent elements $u_1,\ldots,u_t\in\bbC_\infty$,
\begin{equation}
    \label{eq:denis-schanuel}
    \trdeg_k
    k(u_1,\ldots,u_t,e_C(u_1),\ldots,e_C(u_t))
    \geq t.
\end{equation}
We refer to this conjecture as the Denis-Schanuel conjecture. When the arguments $u_1,\ldots,u_t$ are algebraic over $k$, the conjecture follows from Thiery's analogue of the Lindemann-Weierstrass theorem for Drinfeld modules \cite{thiery1995}. When the exponential values $e_C(u_1),\ldots,e_C(u_t)$ are algebraic over $k$, it follows from the work of Papanikolas on the Galois theory of Anderson-Drinfeld motives \cite[Theorem~1.2.6]{papanikolas2008}.

The methods introduced by Anderson, Brownawell and Papanikolas \cite{abp2004,papanikolas2008} have since led to a complete description of the algebraic relations among many special values in positive characteristic, including the Carlitz zeta values \cite{changyu2007} and the periods, quasi-periods and logarithms of algebraic points of Drinfeld modules \cite{changpapanikolas2012}. These values arise as periods of $t$-motives, that is, as entries of solutions of Frobenius difference equations specialized at a suitable point. Exponential values at algebraic points are of a different nature, in the same way that $e$, unlike $\pi$ and $\log 2$, is not expected to be a classical period. To the best of our knowledge, they are not accessible to these methods, and the results of Thiery and Denis recalled here remain the main sources of algebraic independence results for them.

As in the classical setting, taking $u_1=1$ and $u_2=\widetilde{\pi}$ in the Denis-Schanuel conjecture gives the conjectured algebraic independence of $e_C(1)$ and $\widetilde{\pi}$. This leads to the following motivating problem.
\begin{equation}
    \label{eq:motivating-problem}
    \begin{gathered}
        \text{Are $e_C(1)$ and $\widetilde{\pi}$
        algebraically independent}\\
        \text{over $k$ for every prime power $q$?}
    \end{gathered}
\end{equation}

The individual transcendence of these two elements goes back to the work of Wade in 1941 \cite{wade1941}. In 1995, Denis established their algebraic independence for $q\geq 3$ \cite[Corollary~2(a)]{denis1995}, a result first announced in \cite{denis1993cras}. His proof relies on the existence of two distinct nonzero elements of $\bbF_q$ and therefore does not cover the case $q=2$ \cite[p.~185]{denis1997characteristic}. In 1997, Denis established the linear independence of $1$, $e_C(1)$ and a normalized Carlitz period over $\bbF_2(\theta)$ \cite[Theorem~1]{denis1997irrationality}. The question of algebraic independence for $q=2$ is recorded as open in Pellarin's survey \cite[p.~209]{pellarin2008bourbaki}, and to the best of our knowledge it has remained open since then.

In this paper, we resolve the motivating problem \eqref{eq:motivating-problem} for every prime power $q$. To this end, we develop a general theory of algebraic independence for a class of series containing the values of the Carlitz exponential and its coefficient hyperderivatives. This theory provides a necessary and sufficient criterion for algebraic independence and allows us to study relations between the values of such series and the Carlitz period.

\subsection{Main results}

For every integer $h\geq 0$, let $T_h=\theta^{q^h}\in A$, and let $T$ be an indeterminate over $\overline{k}$. Given an element $\alpha\in\overline{k}$ and a rational function $R\in\overline{k}(T)$, we consider the series
\begin{equation}
    \label{eq:factorial-series}
    S_\alpha(R)
    =
    \sum_{h\geq h_0}
    \frac{\alpha^{q^h}R(T_h)}{D_h},
\end{equation}
where the integer $h_0\geq 0$ is chosen sufficiently large that every summand is defined. Since the elements $T_h$ are pairwise distinct and $R$ has only finitely many poles, such an integer always exists.

The series converges in $\bbC_\infty$. Indeed, the absolute value of $D_h$ is $q^{hq^h}$, whereas the numerator grows at most exponentially in $q^h$. We call such series Carlitz factorial series and refer to $R$ as the rational kernel. Changing the lower summation index changes the series value by an element of $\overline{k}$ and therefore does not affect algebraic independence over $k$.

Taking $R=1$ and $h_0=0$ gives $S_\alpha(1)=e_C(\alpha)$. Nonconstant rational kernels arise naturally from coefficient hyperderivatives of the Carlitz exponential and from specializations of Anderson generating functions \cite{denis1995,changpapanikolas2011}. The class of Carlitz factorial series thus provides a common setting in which to study the algebraic independence of these values.

For every integer $r\geq 0$, define
\begin{equation*}
    K_r(T)=\prod_{j=0}^{r-1}
    (T-\theta^{q^j})
    \in A[T],
\end{equation*}
where $K_0(T)=1$. For a rational function $R\in\overline{k}(T)$, let $R^{(r)}\in\overline{k}(T)$ denote its coefficientwise Frobenius twist, obtained by raising the coefficients of $R$ to the $q^r$-th power while leaving the indeterminate $T$ fixed.

Our first main result reduces the algebraic independence of Carlitz factorial series values to the linear independence of their associated Frobenius kernel sequences.

\begin{theorem}
    \label{thm:independence-criterion}
    Let $t\geq 1$ be an integer, and let
    $\alpha_i\in\overline{k}$ and
    $R_i\in\overline{k}(T)$ for $1\leq i\leq t$.
    Set $x_i=S_{\alpha_i}(R_i)$.
    For every $1\leq i\leq t$ and every integer
    $r\geq 0$, define
    \begin{equation*}
        F_{i,r}(h)
        =
        \alpha_i^{q^h}
        K_r(T_h)R_i^{(r)}(T_h)
    \end{equation*}
    for sufficiently large integers $h$.
    Then the following statements are equivalent.
    \begin{enumerate}
        \item The elements $x_1,\ldots,x_t$ are
        algebraically independent over $k$.
        \item The indexed family of sequences
        $(F_{i,r})_{1\leq i\leq t,\ r\geq 0}$
        is linearly independent over $\overline{k}$
        modulo eventual equality.
    \end{enumerate}
\end{theorem}

Here linear independence modulo eventual equality means that no nontrivial finite linear combination of the sequences vanishes for all sufficiently large integers $h$. In particular, when $\alpha_i=1$ for every $1\leq i\leq t$, the criterion reduces to linear independence over $\overline{k}$ of the rational functions
\begin{equation*}
    K_r(T)R_i^{(r)}(T),
    \qquad 1\leq i\leq t,\quad r\geq 0.
\end{equation*}
Indeed, a nonzero rational function cannot vanish at infinitely many distinct elements $T_h$. In this case, the criterion also admits a module-theoretic interpretation in terms of linear independence over an Ore polynomial ring.

Our second main result concerns the relation between Carlitz factorial series and the Carlitz period. Let
\begin{equation*}
    \mathcal E
    =
    \overline{k}\bigl(
        S_\alpha(R):
        \alpha\in\overline{k},\
        R\in\overline{k}(T)
    \bigr)
    \subseteq\bbC_\infty
\end{equation*}
be the field generated over $\overline{k}$ by all Carlitz factorial series values. The definition of $\mathcal E$ is independent of the choices of lower summation indices in \eqref{eq:factorial-series}.

\begin{theorem}
    \label{thm:period-independence}
    For every prime power $q$, the Carlitz period
    $\widetilde{\pi}$ is transcendental over
    $\mathcal E$.
\end{theorem}

Together, Theorems~\ref{thm:independence-criterion} and~\ref{thm:period-independence} characterize the transcendence degree of the field generated by any finite family of Carlitz factorial series values. Moreover, adjoining the Carlitz period always increases this transcendence degree by one. In particular, for any finite family $x_1,\ldots,x_t$ of Carlitz factorial series values,
\begin{equation*}
    \trdeg_k k(\widetilde{\pi},x_1,\ldots,x_t)
    =
    1+\trdeg_k k(x_1,\ldots,x_t).
\end{equation*}

\subsection{Applications}

As a first application of our main results, we resolve the motivating problem \eqref{eq:motivating-problem}.

\begin{theorem}
    \label{thm:carlitz-e-pi}
    For every prime power $q$,
    \begin{equation*}
        \trdeg_k k(e_C(1),\widetilde{\pi})=2.
    \end{equation*}
\end{theorem}

In particular, this establishes the algebraic independence of $e_C(1)$ and $\widetilde{\pi}$ in the case $q=2$ left open by Denis \cite{denis1995,denis1997irrationality,denis1997characteristic}. For $q\geq 3$, it gives an independent proof of Denis's result through a method that applies uniformly to every finite field $\bbF_q$.

More generally, we obtain the following joint algebraic independence result for the Carlitz period and exponential values at algebraic arguments.

\begin{theorem}
    \label{thm:exponential-values}
    Let $t\geq 1$ be an integer, and let
    $\alpha_1,\ldots,\alpha_t\in\overline{k}$
    be linearly independent over $k$.
    Then
    \begin{equation*}
        \trdeg_k
        k(\widetilde{\pi},e_C(\alpha_1),\ldots,
        e_C(\alpha_t))
        =t+1.
    \end{equation*}
\end{theorem}

This extends the Carlitz case of Thiery's theorem \cite{thiery1995} by establishing joint algebraic independence with the Carlitz period. As a consequence, the Denis-Schanuel conjecture holds on the entire $k$-vector space
\begin{equation*}
    \overline{k}+k\widetilde{\pi}
    \subseteq\bbC_\infty.
\end{equation*}

The theory also applies to hyperderivatives of the Carlitz exponential. In his 1995 paper, Denis proposed a strengthening of his conjecture involving the exponential and its first $p-1$ coefficient derivatives \cite{denis1995}, see also \cite[Conjecture~2.2]{pellarin2017}. Denis had earlier studied the derivatives of the exponential values themselves, and he proved that $1$, $e_C(1)$ and its first $p-2$ derivatives with respect to $\theta$ are linearly independent over $\overline{k}$ \cite{denis1994}, see also \cite{denis1993derivees}. Brownawell and Denis later established linear independence results for hyperderivatives of arbitrary order of logarithms and quasi-logarithms of Drinfeld modules \cite{brownawell1999,brownawelldenis2000}. In a related direction, Denis established the algebraic independence of a normalized Carlitz period and its first derivative in characteristic two \cite{denis1997characteristic}. More recently, Maurischat established the algebraic independence of the Carlitz period and all its Hasse hyperderivatives for every prime power $q$ \cite{maurischat2022}, and Namoijam determined all algebraic relations among the hyperderivatives of periods, quasi-periods, logarithms and quasi-logarithms of Drinfeld modules defined over the separable closure of $k$ \cite{namoijam2025}. These results concern periods and logarithms, whereas our results below concern exponential values at algebraic points.

For every integer $s\geq 0$, let
$\partial_\theta^{[s]}\colon k_\infty\to k_\infty$
denote the Hasse hyperderivative of order $s$ with respect to $\theta$. It is characterized on monomials by
\begin{equation*}
    \partial_\theta^{[s]}(\theta^m)
    =
    \binom{m}{s}\theta^{m-s},
    \qquad m\in\bbZ,
\end{equation*}
and extends continuously to $k_\infty$. Here the binomial coefficients are viewed as elements of the prime field $\bbF_p\subseteq\bbF_q$.

We define the coefficient hyperderivative
$e_C^{[s]}\colon\bbC_\infty\to\bbC_\infty$
of the Carlitz exponential by
\begin{equation*}
    e_C^{[s]}(z)
    =
    \sum_{h=0}^{\infty}
    \partial_\theta^{[s]}
    \left(\frac{1}{D_h}\right)z^{q^h}.
\end{equation*}
Thus $e_C^{[0]}=e_C$, and differentiation is applied to the coefficients of the exponential series before evaluation at $z$. For $0\leq s\leq p-1$, these hyperderivatives agree with the ordinary coefficient derivatives up to multiplication by the nonzero scalar $1/s!$.

The use of Hasse hyperderivatives allows us to consider derivatives of arbitrary order in positive characteristic. We obtain the following result.

\begin{theorem}
    \label{thm:general-hyperderivatives}
    Let $t\geq 1$ and $N\geq 0$ be integers, and let
    $\alpha_1,\ldots,\alpha_t\in\overline{k}$
    be linearly independent over $k$.
    Then
    \begin{equation*}
        \trdeg_k
        k\left(
            \widetilde{\pi},
            e_C^{[s]}(\alpha_i):
            1\leq i\leq t,\ 0\leq s\leq N
        \right)
        =
        1+t(N+1).
    \end{equation*}
\end{theorem}

In particular, taking $t=1$ and $\alpha_1=1$ gives the following result for the Carlitz analogue of $e$ and its hyperderivatives.

\begin{corollary}
    \label{cor:e-hyperderivatives}
    For every prime power $q$ and every integer
    $N\geq 0$,
    \begin{equation*}
        \trdeg_k k\left(
            \widetilde{\pi},
            e_C(1),
            \partial_\theta^{[1]}e_C(1),
            \ldots,
            \partial_\theta^{[N]}e_C(1)
        \right)
        =
        N+2.
    \end{equation*}
\end{corollary}

Theorem~\ref{thm:general-hyperderivatives} establishes the derivative strengthening of the Denis-Schanuel conjecture for algebraic arguments, extends it to coefficient hyperderivatives of arbitrary order, and allows the Carlitz period to be adjoined to the resulting algebraically independent family.

\subsection{Further consequences}

The main theorems also give an exact formula for the transcendence degree of the field generated by any finite family of Carlitz factorial series values. For values $x_i=S_{\alpha_i}(R_i)$ with $1\leq i\leq t$ as in Theorem~\ref{thm:independence-criterion}, let $d$ be the largest cardinality of a subset $I\subseteq\{1,\ldots,t\}$ for which the family of sequences $(F_{i,r})_{i\in I,\ r\geq 0}$ is linearly independent over $\overline{k}$ modulo eventual equality.

\begin{corollary}
    \label{cor:trdeg}
    With this notation,
    \begin{equation*}
        \trdeg_k k(x_1,\ldots,x_t)=d
        \quad\text{and}\quad
        \trdeg_k k(\widetilde{\pi},x_1,\ldots,x_t)=d+1.
    \end{equation*}
    Moreover, if $x_1,\ldots,x_t$ are algebraically dependent over $k$, then there exist elements $c_{i,r}\in\overline{k}$, finitely many of them nonzero and not all zero, and an element $c\in\overline{k}$ such that
    \begin{equation*}
        \sum_{i=1}^{t}\sum_{r\geq 0}c_{i,r}\,x_i^{q^r}=c.
    \end{equation*}
\end{corollary}

In other words, every algebraic relation among Carlitz factorial series values is explained by an affine relation among their Frobenius powers.

The next consequence makes precise the statement after Theorem~\ref{thm:exponential-values}. Every element $u$ of $\overline{k}+k\widetilde{\pi}$ can be written uniquely as $u=\alpha+c\widetilde{\pi}$ with $\alpha\in\overline{k}$ and $c\in k$, because $\widetilde{\pi}$ is transcendental over $k$.

\begin{corollary}
    \label{cor:mixed}
    Let $u_1,\ldots,u_t\in\overline{k}+k\widetilde{\pi}$, write $u_i=\alpha_i+c_i\widetilde{\pi}$ with $\alpha_i\in\overline{k}$ and $c_i\in k$, and let $r$ be the dimension over $k$ of the $k$-vector space spanned by $\alpha_1,\ldots,\alpha_t$. Then
    \begin{equation*}
        \trdeg_k k(u_1,\ldots,u_t,e_C(u_1),\ldots,e_C(u_t))
        =
        \begin{cases}
            r, & \text{if } c_i=0 \text{ for every } i,\\
            r+1, & \text{otherwise.}
        \end{cases}
    \end{equation*}
    In particular, the Denis-Schanuel conjecture \eqref{eq:denis-schanuel} holds for every family of $k$-linearly independent elements of $\overline{k}+k\widetilde{\pi}$.
\end{corollary}

Finally, for separable algebraic arguments we may differentiate the exponential values themselves instead of the coefficients of the exponential series. If $\alpha\in\overline{k}$ is separable over $k$, then the Hasse hyperderivatives $\partial_\theta^{[s]}$ extend uniquely from $k_\infty$ to the finite extension $k_\infty(\alpha)$, which contains $e_C(\alpha)$. We may therefore consider the total hyperderivatives $\partial_\theta^{[s]}\bigl(e_C(\alpha)\bigr)$.

\begin{corollary}
    \label{cor:total-hyperderivatives}
    Let $t\geq 1$ and $N\geq 0$ be integers, and let $\alpha_1,\ldots,\alpha_t\in\overline{k}$ be separable over $k$ and linearly independent over $k$. Then
    \begin{equation*}
        \trdeg_k
        k\left(
            \widetilde{\pi},
            \partial_\theta^{[s]}\bigl(e_C(\alpha_i)\bigr):
            1\leq i\leq t,\ 0\leq s\leq N
        \right)
        =
        1+t(N+1).
    \end{equation*}
\end{corollary}

For $\alpha_1=1$ the total and coefficient hyperderivatives coincide, and Corollary~\ref{cor:total-hyperderivatives} reduces to Corollary~\ref{cor:e-hyperderivatives}. For inseparable arguments the statement with coefficient hyperderivatives is the natural one, since the derivation $\partial_\theta^{[1]}$ does not extend to a field containing a $p$-th root of $\theta$.

\medskip

The proofs exploit the compatibility of the Carlitz factorials with the Frobenius endomorphism. For all integers $h\geq r\geq 0$, we have
\begin{equation*}
    D_h=D_{h-r}^{q^r}K_r(T_h),
\end{equation*}
which allows us to express the Frobenius powers of factorial series values using a common sequence of denominators. One implication of Theorem~\ref{thm:independence-criterion} follows directly from this identity. The converse combines arithmetic estimates for finite partial sums and series tails with cancellation arguments involving Frobenius powers and Moore determinants.

The proof of Theorem~\ref{thm:period-independence} extends the arithmetic approximation method to relations involving the Carlitz period by using its infinite product representation. The applications then follow by identifying the rational kernels associated with exponential values and coefficient hyperderivatives and establishing the required linear independence of their Frobenius kernel sequences.

\paragraph{Organization of the paper.}
Section~\ref{sec:prelim} collects the properties of the Carlitz factorials, the approximation of factorial series by their partial sums, and the arithmetic estimates used throughout. Section~\ref{sec:matrix} develops the cancellation construction, namely a determinant estimate for Moore matrices with blocks of distinct weights and a common expansion for products of approximation errors. Theorem~\ref{thm:independence-criterion} is proved in Section~\ref{sec:criterion}, which begins with an explanation of the main idea in the simplest case, and Theorem~\ref{thm:period-independence} in Section~\ref{sec:period}. Section~\ref{sec:applications} contains the proofs of Theorems~\ref{thm:carlitz-e-pi} to~\ref{thm:general-hyperderivatives} and Corollaries~\ref{cor:e-hyperderivatives} to~\ref{cor:total-hyperderivatives}. We close with some remarks in Section~\ref{sec:concluding} and describe the formal verification in Section~\ref{sec:formal}.

\paragraph{Formal verification.}
All the results stated above have been formalized in the Lean~4 proof assistant \cite{demoura2021lean4} using the Mathlib library \cite{mathlib2020}, and the proofs are checked by the Lean kernel. The formalization and the statements it proves are described in Section~\ref{sec:formal}. The formalization of all these results has also been independently verified and registered in the Palomar registry \cite{palomar2026carlitz}, where the verification record is available as
\href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-05-000044&version=2}
{entry PALOMAR-2026-12-05-000044, version~2}.

\section{Preliminaries}\label{sec:prelim}
In this section we fix the notation used throughout the paper and collect the elementary properties of the Carlitz factorials on which all our arguments rest. We also show how a Carlitz factorial series is approximated by its partial sums, and we record two arithmetic facts that will later be played against each other. The first is that the approximation errors can be computed exactly, and the second is that a nonzero algebraic number with a controlled denominator cannot be too small.

\subsection{Notation and conventions}

Throughout, $q=p^f$ is a power of the prime $p$. We write $v$ for the valuation on $\bbC_\infty$ associated with $|\cdot|_\infty$, that is, $v(x)=-\log_q|x|_\infty$, so that $v(\theta)=-1$ and $v(a)=-\deg_\theta a$ for every nonzero $a\in A$. We put $v(0)=+\infty$ and write $\bbN=\{0,1,2,\ldots\}$.

Since the $q^r$-th power map is a field automorphism of $\overline{k}$, we may apply it to the coefficients of a polynomial or a rational function. For a polynomial or rational function $F$ in any number of variables with coefficients in $\overline{k}$, we denote by $F^{(r)}$ the function obtained by raising every coefficient of $F$ to the power $q^r$. We call $F^{(r)}$ the $r$-th Frobenius twist of $F$. Because the $q^r$-th power map is additive in characteristic $p$, we have
\begin{equation}\label{eq:twist-eval}
    F(y_1,\ldots,y_m)^{q^r}=F^{(r)}\bigl(y_1^{q^r},\ldots,y_m^{q^r}\bigr)
\end{equation}
for all $y_1,\ldots,y_m\in\bbC_\infty$ at which $F$ is defined. For example, if $Q\in A[T]$ and $h\geq 0$, then $Q(T_h)^{q^r}=Q^{(r)}(T_{h+r})$, since $T_h^{q^r}=T_{h+r}$. Note also that $F^{(r)}=F$ whenever all coefficients of $F$ lie in $\Fq$.

Our proofs compare quantities depending on a large integer $n$, the truncation index, while several other parameters are kept fixed. We write $O(\cdot)$ for a quantity bounded in absolute value by a constant multiple of its argument, where the constant may depend on all data fixed at that point of the argument but not on $n$. When we want to stress that the constant also depends on a parameter $g$, we write $O_g(\cdot)$. A family of elements of $\bbC_\infty$ depending on $n$ is called bounded if their valuations are bounded from below independently of $n$.

\subsection{Carlitz factorials}

Since $(\theta^{q^h}-\theta^{q^j})^q=\theta^{q^{h+1}}-\theta^{q^{j+1}}$, the definition of the Carlitz factorials can be written as
\begin{equation}\label{eq:Dprod}
    D_h=\prod_{j=0}^{h-1}(T_h-T_j),
    \qquad
    \deg_\theta D_h=hq^h,
    \qquad
    v(D_h)=-hq^h.
\end{equation}
Indeed, every factor $T_h-T_j$ with $j<h$ has degree $q^h$ in $\theta$. In particular, the terms of the Carlitz exponential satisfy $v(z^{q^h}/D_h)=q^h(v(z)+h)$, so that $e_C(z)$ converges for every $z\in\bbC_\infty$.

The following identity expresses the compatibility between the factorials and the Frobenius endomorphism mentioned in the introduction. It is the starting point of all our constructions.

\begin{lemma}\label{lem:align}
    For all integers $h\geq r\geq 0$,
    \begin{equation}\label{eq:factoralign}
        D_h=D_{h-r}^{q^r}\,K_r(T_h).
    \end{equation}
    Moreover, for all integers $r,j\geq 0$,
    \begin{equation}\label{eq:Kcompose}
        K_{r+j}(T)=K_r(T)\,K_j^{(r)}(T).
    \end{equation}
\end{lemma}

\begin{proof}
    In the product \eqref{eq:Dprod}, we separate the $r$ factors with $j<r$ from the others. The first $r$ factors give $\prod_{j<r}(T_h-\theta^{q^j})=K_r(T_h)$. The remaining factors are $T_h-T_j$ with $r\leq j<h$, and these are exactly the $q^r$-th powers of the factors $T_{h-r}-T_{j-r}$ of $D_{h-r}$. This proves \eqref{eq:factoralign}. Splitting the defining product of $K_{r+j}$ at the index $r$ gives \eqref{eq:Kcompose} in the same way, since $T-\theta^{q^{r+i}}$ is the $r$-th twist of $T-\theta^{q^i}$.
\end{proof}

\subsection{Factorial series and their approximations}\label{subsec:approximations}

We now consider Carlitz factorial series. We first observe that their data may be normalized in a convenient way.

\begin{lemma}\label{lem:normalize}
    Let $R_1,\ldots,R_t\in\overline{k}(T)$. There exists a nonzero polynomial $Q\in A[T]$ such that $N_i=QR_i$ belongs to $\overline{k}[T]$ for every $1\leq i\leq t$.
\end{lemma}

\begin{proof}
    Let $Q_0\in\overline{k}[T]$ be a nonzero common denominator of the $R_i$, and factor it as $Q_0=c\prod_\beta(T-\beta)^{m_\beta}$ over $\overline{k}$. Each factor $T-\beta$ divides the minimal polynomial $\mu_\beta\in k[T]$ of $\beta$ over $k$. Hence $Q_0$ divides $\prod_\beta\mu_\beta^{m_\beta}\in k[T]$, and we obtain $Q$ by multiplying this product by a nonzero element of $A$ that clears the denominators of its coefficients.
\end{proof}

Let now $\alpha_1,\ldots,\alpha_t\in\overline{k}$ and $R_1,\ldots,R_t\in\overline{k}(T)$. By Lemma~\ref{lem:normalize} we write $R_i=N_i/Q$ with $N_i\in\overline{k}[T]$ and a common denominator $Q\in A[T]$. Since $Q$ has finitely many roots and the elements $T_h$ are pairwise distinct, we may choose a single lower summation index $h_0$ such that $Q(T_h)\neq 0$ for every $h\geq h_0$. As explained in the introduction, changing the lower summation index changes each value by an element of $\overline{k}$. This does not affect any of our statements, so we use this common index $h_0$ throughout and set
\begin{equation*}
    x_i=S_{\alpha_i}(R_i)=\sum_{h\geq h_0}\frac{\alpha_i^{q^h}N_i(T_h)}{Q(T_h)D_h}.
\end{equation*}

We may moreover assume that the $\alpha_i$ and the coefficients of the $N_i$ are integral over $A$. To see this, choose a nonzero $a\in A$ such that $a\alpha_i$ and $a$ times every coefficient of $N_i$ are integral over $A$ for every $i$. Since $a$ is a polynomial in $\theta$ with coefficients in $\Fq$, we have $a^{q^h}=a(T_h)$, where $a(T)\in\Fq[T]$ is obtained by replacing $\theta$ with $T$. Consequently,
\begin{equation*}
    \frac{\alpha_i^{q^h}N_i(T_h)}{Q(T_h)}
    =
    \frac{(a\alpha_i)^{q^h}\,(aN_i)(T_h)}{\widetilde{Q}(T_h)},
    \qquad
    \widetilde{Q}(T)=a\,a(T)\,Q(T)\in A[T].
\end{equation*}
The new kernel is $aN_i/\widetilde{Q}=R_i/a(T)$, and since $a(T)$ has coefficients in $\Fq$ it is not changed by Frobenius twists. The associated sequences of Theorem~\ref{thm:independence-criterion} are therefore unchanged, because the factor $a(T_h)$ coming from $(a\alpha_i)^{q^h}$ cancels the factor $a(T_h)$ in the denominator. Neither the values $x_i$ nor the sequences $F_{i,r}$ change under this normalization. Moreover $\widetilde{Q}(T_h)=a\,a^{q^h}Q(T_h)\neq 0$ for $h\geq h_0$.

From now on we fix a finite extension $K$ of $k$ inside $\overline{k}$ containing the $\alpha_i$ and the coefficients of the $N_i$, together with the coefficients of any polynomial relation considered later. We write $\OB_K$ for the integral closure of $A$ in $K$. We use the following standard facts about this ring. It is a finitely generated $A$-module, every element of $K$ becomes integral after multiplication by a nonzero element of $A$, and every polynomial expression in elements of $\OB_K$ with coefficients in $A$ lies again in $\OB_K$.

\paragraph{Approximants and errors.}
Fix an integer $d\geq 0$, which will be the largest Frobenius exponent used. For $0\leq r\leq d$ and $n\geq h_0+d$, we define the approximants
\begin{equation}\label{eq:approximants}
    X_{i,r}
    =
    \left(
        \sum_{h=h_0}^{n-r}
        \frac{\alpha_i^{q^h}R_i(T_h)}{D_h}
    \right)^{q^r}
    \in K,
    \qquad
    \XX_r=(X_{1,r},\ldots,X_{t,r}).
\end{equation}
Thus $X_{i,r}$ is the $q^r$-th power of a partial sum of $x_i$, truncated so that the last term has index $n-r$. The point of this truncation is that the errors of all these approximants begin at the same index $n+1$, as the following computation shows. Raising the tail of $x_i$ to the power $q^r$ and applying \eqref{eq:twist-eval} and Lemma~\ref{lem:align} with $h$ replaced by $h+r$, we obtain the exact identity
\begin{equation}\label{eq:tail}
    x_i^{q^r}-X_{i,r}=\sum_{h>n}B_{i,r,h},
    \qquad
    B_{i,r,h}=\frac{\alpha_i^{q^h}K_r(T_h)R_i^{(r)}(T_h)}{D_h}
    =\frac{F_{i,r}(h)}{D_h}.
\end{equation}
Here we used that $(\alpha_i^{q^{h-r}}R_i(T_{h-r}))^{q^r}=\alpha_i^{q^h}R_i^{(r)}(T_h)$ and $D_{h-r}^{q^r}=D_h/K_r(T_h)$. The sequences $F_{i,r}$ of Theorem~\ref{thm:independence-criterion} thus appear naturally as the numerators of the approximation errors of the Frobenius powers $x_i^{q^r}$.

\begin{lemma}\label{lem:tailbound}
    The series defining $x_i$ converges in $\bbC_\infty$, and $X_{i,r}$ tends to $x_i^{q^r}$ as $n$ tends to infinity. Moreover, for every $d\geq 0$ there exists a constant $c_d$ such that
    \begin{equation}\label{eq:tailbound}
        v(B_{i,r,h})\geq(h-c_d)q^h
    \end{equation}
    for all $1\leq i\leq t$, $0\leq r\leq d$ and $h\geq h_0+d$. The same statements hold after applying any $k$-embedding $\sigma\colon K\to\bbC_\infty$ to the data $\alpha_i$ and $N_i$.
\end{lemma}

\begin{proof}
    Let $P$ be a nonzero polynomial with coefficients in $\overline{k}$. Since $v(T_h)=-q^h$, the leading monomial of $P$ has strictly smaller valuation at $T_h$ than all other monomials once $h$ is large. Hence $v(P(T_h))=-(\deg P)q^h+O(1)$. Applying this to the numerator and denominator of $R_i^{(r)}$, of which there are finitely many for $0\leq r\leq d$, we find $v(R_i^{(r)}(T_h))\geq -c\,q^h$ for some constant $c$ and all large $h$. Together with $v(K_r(T_h))=-rq^h$, $v(\alpha_i^{q^h})=q^hv(\alpha_i)$ and $v(D_h)=-hq^h$, this gives \eqref{eq:tailbound} for all large $h$, and the finitely many remaining indices are covered by enlarging $c_d$. For $h\geq h_0+d$ the denominator $Q^{(r)}(T_h)=Q(T_{h-r})^{q^r}$ is nonzero by the choice of $h_0$, so every $B_{i,r,h}$ in this range is defined. In particular, the terms of the series tend to zero, so the series converges in the complete field $\bbC_\infty$, and \eqref{eq:tail} shows that $X_{i,r}$ tends to $x_i^{q^r}$. The conjugate data have the same shape, so the same argument applies to them.
\end{proof}

\subsection{Denominators and a Liouville-type estimate}

We now bound the denominators of the approximants. By the normalization above, the $\alpha_i$ and the coefficients of the $N_i$ lie in $\OB_K$.

\begin{lemma}\label{lem:denom}
    For fixed $d\geq 0$, the nonzero element
    \begin{equation}\label{eq:Gn}
        G_n=D_n\prod_{r=0}^{d}\prod_{h=h_0}^{n-r}Q(T_h)^{q^r}\in A
    \end{equation}
    satisfies $G_nX_{i,r}\in\OB_K$ for all $1\leq i\leq t$ and $0\leq r\leq d$. Moreover,
    \begin{equation}\label{eq:Gdegree}
        \deg_\theta G_n=nq^n+O(q^n).
    \end{equation}
\end{lemma}

\begin{proof}
    By \eqref{eq:twist-eval}, the summand of $X_{i,r}$ with index $h$ is
    \begin{equation*}
        \frac{\alpha_i^{q^{h+r}}\,N_i^{(r)}(T_{h+r})}{Q(T_h)^{q^r}\,D_h^{q^r}}.
    \end{equation*}
    Its numerator lies in $\OB_K$. The factor $Q(T_h)^{q^r}$ of the denominator occurs in the product \eqref{eq:Gn}, and $D_h^{q^r}$ divides $D_{h+r}$ by \eqref{eq:factoralign}, which in turn divides $D_n$ because $h+r\leq n$ and $D_{j+1}=(T_{j+1}-\theta)D_j^q$. This proves the first assertion. For the degree, let $u=\deg_TQ$. There is a constant $c$ such that $\deg_\theta Q(T_h)\leq uq^h+c$ for all $h$. Hence, for every $r\leq d$,
    \begin{equation*}
        \sum_{h=h_0}^{n-r}q^r\deg_\theta Q(T_h)
        \leq
        u\sum_{h=h_0}^{n-r}q^{h+r}+c(n+1)q^r
        =O(q^n),
    \end{equation*}
    and \eqref{eq:Gdegree} follows from \eqref{eq:Dprod}.
\end{proof}

The next lemma is the function field analogue of the fact that a nonzero rational number with denominator $b$ has absolute value at least $1/b$. It will be applied to auxiliary algebraic numbers, and it is the only place where the arithmetic of $A$ enters our arguments.

\begin{lemma}\label{lem:norm}
    Let $\kappa=[K:k]$. Let $z\in K$ be nonzero, and let $J\in A$ be nonzero with $Jz\in\OB_K$. Suppose that $H\geq 0$ satisfies $v(\sigma(z))\geq -H$ for every $k$-embedding $\sigma\colon K\to\bbC_\infty$. Then
    \begin{equation}\label{eq:normbound}
        v(z)\leq\kappa\deg_\theta J+\kappa H.
    \end{equation}
\end{lemma}

\begin{proof}
    The norm $\NN_{K/k}(Jz)$ is integral over $A$ and lies in $k$. Since $A$ is integrally closed, it belongs to $A$, and it is nonzero because $Jz\neq 0$. A nonzero element of $A$ has nonpositive valuation. Writing $m_\sigma$ for the inseparable multiplicity of the embedding $\sigma$, so that $\sum_\sigma m_\sigma=\kappa$, we obtain
    \begin{equation*}
        0\geq v\bigl(\NN_{K/k}(Jz)\bigr)
        =-\kappa\deg_\theta J+\sum_\sigma m_\sigma\,v(\sigma(z)).
    \end{equation*}
    The inclusion of $K$ in $\bbC_\infty$ occurs among the $\sigma$ with multiplicity at least one. Bounding all other terms from below by $-H$ gives \eqref{eq:normbound}.
\end{proof}

In our applications, $z=z_n$ depends on $n$ and is bounded at every embedding independently of $n$. The lemma then says that $v(z_n)\leq\kappa\deg_\theta J_n+O(1)$. The proofs of both main theorems consist in constructing such a nonzero $z_n$ whose valuation is much larger than this bound.

\subsection{Coordinates in an order}\label{subsec:order}

To handle algebraic coefficients, we write them in a basis over $A$. Let $\mathcal{A}\subseteq\OB_K$ be a finite set containing $\theta$, and let $\OB=A[\mathcal{A}]$ be the $A$-algebra it generates. It is an $A$-submodule of the finitely generated $A$-module $\OB_K$ and is therefore finitely generated. It is also torsion free, so it is a free $A$-module of finite rank because $A$ is a principal ideal domain. We fix a basis $\eta_1,\ldots,\eta_m$ of $\OB$ over $A$.

Every element $b\in\OB$ can be written uniquely as $b=\sum_{l=1}^m a_l\eta_l$ with $a_l\in A$. We call the integer $\max_l\deg_\theta a_l$ the height of $b$. Since $\eta_l\eta_{l'}$ is again an $A$-linear combination of the basis elements, there is a constant $c_\OB$ such that the height of a product is at most the sum of the heights of the factors plus $c_\OB$. In particular, a product of at most $\ell$ elements of $\mathcal{A}$ has height at most $c_\mathcal{A}\ell$ for some constant $c_\mathcal{A}$.

For an integer $\mu_0\geq 0$, let $V(\mu_0)$ be the $\Fq$-vector space spanned by the elements $\theta^\mu\eta_l$ with $0\leq\mu\leq\mu_0$ and $1\leq l\leq m$. These elements form a basis of $V(\mu_0)$ over $\Fq$, since $\eta_1,\ldots,\eta_m$ are linearly independent over $A$, so
\begin{equation}\label{eq:Vdim}
    \dim_{\Fq}V(\mu_0)=m(\mu_0+1).
\end{equation}
The space $V(\mu_0)$ consists precisely of the elements of $\OB$ of height at most $\mu_0$. The importance of these coordinates for us is their behaviour under Frobenius. If $b=\sum_{\mu,l}\eps_{\mu,l}\theta^\mu\eta_l$ with $\eps_{\mu,l}\in\Fq$, then
\begin{equation}\label{eq:frobcoords}
    b^{q^r}=\sum_{\mu,l}\eps_{\mu,l}\,(\theta^\mu\eta_l)^{q^r}
    \qquad\text{for every } r\geq 0,
\end{equation}
because the $q^r$-th power map is additive and fixes $\Fq$. In other words, the coordinates of $b^{q^r}$ with respect to the family $\bigl((\theta^\mu\eta_l)^{q^r}\bigr)_{\mu,l}$ do not depend on $r$.

\subsection{Products of factorial kernels}

When a polynomial relation is expanded around the approximants \eqref{eq:approximants}, products of the errors \eqref{eq:tail} occur. Each error with index $h$ contains a factor $K_r(T_h)$, and a product of errors therefore contains a product of such factors. The following identity shows that these products can be grouped according to a single integer, which we call their weight.

\begin{lemma}\label{lem:carry}
    For all integers $r,h\geq 0$,
    \begin{equation}\label{eq:carry}
        K_r(T_h)^q=K_r(T_{h+1})\,\frac{T_{h+1}-\theta^{q^r}}{T_{h+1}-\theta}.
    \end{equation}
    Let $D,g\geq 1$ be fixed integers, let $1\leq\ell\leq D$ and let $j_1,\ldots,j_\ell\in\{1,\ldots,g\}$. Put $W=\sum_{i=1}^{\ell}q^{j_i}$, write $W=\sum_{j\geq 1}\delta_jq^j$ in base $q$ with digits $0\leq\delta_j<q$, and define
    \begin{equation}\label{eq:KW}
        K_{W,r}(n)=\prod_{j\geq 1}K_r(T_{n+j})^{\delta_j}\in A.
    \end{equation}
    Then there is a polynomial $\mathcal{C}_n(U)\in k[U]$ of degree at most $D$, independent of $r$, such that
    \begin{equation}\label{eq:carried}
        \prod_{i=1}^{\ell}K_r(T_{n+j_i})=K_{W,r}(n)\,\mathcal{C}_n\bigl(\theta^{q^r}\bigr)
    \end{equation}
    for every $r\geq 0$. The coefficients of $\mathcal{C}_n$ are polynomials in the elements $T_{n+j}$ and $(T_{n+j}-\theta)^{-1}$ with $1\leq j\leq g+D$, with coefficients in $\Fq$. Finally, for fixed $W$ and $r$,
    \begin{equation}\label{eq:KWlimit}
        \theta^{-rWq^n}K_{W,r}(n)\longrightarrow 1
        \qquad(n\to\infty).
    \end{equation}
\end{lemma}

\begin{proof}
    Raising the defining product of $K_r(T_h)$ to the power $q$ gives $\prod_{i=1}^{r}(T_{h+1}-\theta^{q^i})$. This differs from $K_r(T_{h+1})=\prod_{i=0}^{r-1}(T_{h+1}-\theta^{q^i})$ exactly by the factor in \eqref{eq:carry}.

    Consider now the product on the left of \eqref{eq:carried}. Whenever $q$ of its factors have the same index $n+j$, we replace them by the single factor $K_r(T_{n+j+1})$ and the factor $(T_{n+j+1}-U)/(T_{n+j+1}-\theta)$ evaluated at $U=\theta^{q^r}$, using \eqref{eq:carry}. This is exactly a carry in the base $q$ addition of the powers $q^{j_i}$. Each step preserves the weight $W$ and decreases the number of factors by $q-1$, so there are at most $D$ steps, and every index occurring is at most $n+g+D$. When no further step is possible, the multiplicity of each index $n+j$ is the base $q$ digit $\delta_j$ of $W$, and the product of the factors depending on $U$ is the required polynomial $\mathcal{C}_n$. Finally, for fixed $r$ and $j$,
    \begin{equation*}
        \theta^{-rq^{n+j}}K_r(T_{n+j})=\prod_{i=0}^{r-1}\bigl(1-\theta^{q^i-q^{n+j}}\bigr)\longrightarrow 1,
    \end{equation*}
    and \eqref{eq:KWlimit} follows by taking the product over $j$ with multiplicities $\delta_j$.
\end{proof}

\begin{example}
    For $q=2$, applying \eqref{eq:carry} twice gives
    \begin{equation*}
        K_r(T_h)^2K_r(T_{h+1})
        =K_r(T_{h+2})\,
        \frac{T_{h+1}-\theta^{2^r}}{T_{h+1}-\theta}\,
        \frac{T_{h+2}-\theta^{2^r}}{T_{h+2}-\theta}.
    \end{equation*}
    Three kernels of weight $2^{h}+2^{h}+2^{h+1}=2^{h+2}$ have been replaced by a single kernel of the same weight, at the cost of a quadratic polynomial in $\theta^{2^r}$. It is this identity that allows us to group the terms of our expansions by weight rather than by their individual indices.
\end{example}

\section{The cancellation construction}\label{sec:matrix}
The proofs of both main theorems follow the same pattern. Starting from a hypothetical algebraic relation, we form an algebraic number $z_n$ as a linear combination of the Frobenius twists of the relation, evaluated at the approximants of Section~\ref{subsec:approximations}. The coefficients of this combination are chosen so that the first terms of the error expansion cancel, while one prescribed term survives. This section provides the two tools needed for this cancellation. The first is a determinant estimate that produces the coefficients. The second is an expansion showing that the errors to be cancelled have the shape required by the first.

\subsection{Moore determinants with distinct block weights}

For elements $\xi_1,\ldots,\xi_m\in\bbC_\infty$, the Moore matrix is the square matrix $(\xi_a^{q^r})_{1\leq a\leq m,\ 0\leq r<m}$. Its determinant is nonzero if and only if $\xi_1,\ldots,\xi_m$ are linearly independent over $\Fq$. We recall the short argument. A linear relation over $\Fq$ between the $\xi_a$ remains valid after raising it to any power $q^r$, so it gives a relation between the rows of the matrix. Conversely, if the determinant vanishes, there is a nonzero vector $(c_0,\ldots,c_{m-1})$ with $\sum_rc_r\xi_a^{q^r}=0$ for every $a$. The polynomial $\sum_rc_rX^{q^r}$ is $\Fq$-linear as a function and has degree at most $q^{m-1}$. It therefore cannot vanish on the $\Fq$-span of $\xi_1,\ldots,\xi_m$, which has $q^m$ elements if the $\xi_a$ are independent. The same criterion holds when the columns are indexed by any $m$ consecutive integers, since the determinant is then a Frobenius power of the previous one.

We need a version of this fact for matrices whose rows grow at different rates. The rows are grouped into blocks, and in the block with weight $w$ the entry in column $r$ grows like $\theta^{rwq^n}$. The next lemma says that the determinant is then dominated by the product of the Moore determinants of the blocks, placed along the diagonal so that the heaviest block receives the last columns.

\begin{lemma}[Weighted block determinant]\label{lem:matrix}
    Let $w_1<\cdots<w_s$ be nonnegative integers and let $m_1,\ldots,m_s\geq 1$ be integers with sum $m$. For each $n$, let $M_n$ be an $m\times m$ matrix with entries in $\bbC_\infty$, whose rows are indexed by pairs $(j,a)$ with $1\leq j\leq s$ and $1\leq a\leq m_j$, and whose columns are indexed by $r=0,\ldots,m-1$. Suppose that
    \begin{equation}\label{eq:matrixlim}
        \theta^{-rw_jq^n}(M_n)_{(j,a),r}\longrightarrow\xi_{j,a}^{q^r}
        \qquad(n\to\infty),
    \end{equation}
    where, for every $j$, the elements $\xi_{j,1},\ldots,\xi_{j,m_j}$ are linearly independent over $\Fq$. Put $b_j=m_1+\cdots+m_{j-1}$ and
    \begin{equation}\label{eq:Cn}
        C_n^*=q^n\sum_{j=1}^{s}w_j\sum_{r=b_j}^{b_j+m_j-1}r.
    \end{equation}
    Then $\theta^{-C_n^*}\det M_n$ tends to a nonzero limit. Moreover, every cofactor of $M_n$ multiplied by $\theta^{-C_n^*}$ is bounded. This boundedness statement holds as soon as the normalized entries in \eqref{eq:matrixlim} are bounded, without any independence assumption.
\end{lemma}

\begin{proof}
    We group the terms of the Leibniz expansion of $\det M_n$ according to which columns are used by each block of rows. Such a grouping is described by a partition $(J_1,\ldots,J_s)$ of $\{0,\ldots,m-1\}$ with $|J_j|=m_j$, which we call an allocation. After factoring out the powers of $\theta$ in \eqref{eq:matrixlim}, the contribution of an allocation is $\theta^{E}$ times a signed product of determinants of normalized entries, where
    \begin{equation*}
        E=q^n\sum_{j=1}^{s}w_j\sum_{r\in J_j}r.
    \end{equation*}
    The normalized entries are bounded. Suppose now that $i<j$, and that some $r\in J_i$ and $r'\in J_j$ satisfy $r>r'$. Exchanging these two columns between the blocks increases $E$ by $q^n(w_j-w_i)(r-r')>0$. Hence the unique allocation maximizing $E$ gives the consecutive columns $J_j=\{b_j,\ldots,b_j+m_j-1\}$ to the $j$-th block, and its exponent is $C_n^*$. Since all weights and column indices are integers, every other allocation has exponent at most $C_n^*-q^n$, so its contribution tends to zero after multiplication by $\theta^{-C_n^*}$.

    For the maximizing allocation, the normalized contribution converges by \eqref{eq:matrixlim} to a signed product of the determinants
    \begin{equation*}
        \det\bigl(\xi_{j,a}^{q^r}\bigr)_{1\leq a\leq m_j,\ b_j\leq r<b_j+m_j},
        \qquad 1\leq j\leq s.
    \end{equation*}
    These are Moore determinants with consecutive columns, and they are nonzero by the independence assumption. This proves the first assertion.

    Finally, a term of a cofactor corresponds to an allocation of all rows but one and all columns but one. Assigning the missing column to the missing row adds a nonnegative amount to its exponent, since all weights and column indices are nonnegative. The exponent of the term is therefore at most $C_n^*$, and after normalization the term is bounded. A cofactor is a finite sum of such terms, which proves the last assertion. Only the boundedness of the normalized entries was used in this step.
\end{proof}

We use the lemma in the following form. Fix a row $y_*$ of $M_n$. For every column $r$, let $c'_r$ be $\theta^{-C_n^*}$ times the cofactor of the entry of $M_n$ in row $y_*$ and column $r$. Expanding the determinant along the row $y_*$, and noting that a matrix with two equal rows has determinant zero, we obtain
\begin{equation}\label{eq:cofactor}
    \sum_{r}c'_r(M_n)_{y,r}=0\quad\text{for every row }y\neq y_*,
    \qquad
    \sum_rc'_r(M_n)_{y_*,r}=\theta^{-C_n^*}\det M_n.
\end{equation}
Under the hypotheses of Lemma~\ref{lem:matrix}, the vector $c'=(c'_r)_r$ is bounded, it annihilates every row except $y_*$, and its pairing with the row $y_*$ tends to a nonzero limit. This is the mechanism by which we cancel all but one prescribed term.

\subsection{A common expansion for products of errors}\label{subsec:expansion}

We now describe the errors that will be cancelled. We keep the normalized data of Section~\ref{subsec:approximations}, namely $\alpha_i\in\OB_K$, $N_i\in\OB_K[T]$ and $Q\in A[T]$, together with the approximants $X_{i,r}$ for $0\leq r\leq d$. Let $u=\deg_TQ$ and let $\beta\in A$ be the leading coefficient of $Q$. Fix integers $D,g\geq 1$.

The denominators $Q^{(r)}(T_h)$ of the errors depend on $r$, and we remove them by a common factor. For $0\leq r\leq d$ we put
\begin{equation}\label{eq:colmult}
    \Lambda_n=Du\sum_{j=1}^{g}q^{n+j},
    \qquad
    C_r=\theta^{-\Lambda_n}\prod_{j=1}^{g}Q^{(r)}(T_{n+j})^D\in k.
\end{equation}
Comparing the leading monomial of $Q^{(r)}$ at $T_{n+j}$ with its other monomials, we find
\begin{equation}\label{eq:Climit}
    C_r\longrightarrow\beta^{Dgq^r}\qquad(n\to\infty),
\end{equation}
and $\Lambda_n=O_g(q^n)$. In particular $C_r$ is nonzero and bounded for large $n$.

Next we record the first $g$ errors of each approximant in a polynomial. Let $S$ be an indeterminate and define
\begin{equation}\label{eq:Epoly}
    \begin{aligned}
        E_{i,r,n}(S)&=\sum_{j=1}^{g}
        \frac{\alpha_i^{q^{n+j}}K_r(T_{n+j})R_i^{(r)}(T_{n+j})}{K_j(T_{n+j})}\,S^{q^j}\in K[S],\\
        \EE_{r,n}&=(E_{1,r,n},\ldots,E_{t,r,n}).
    \end{aligned}
\end{equation}
By Lemma~\ref{lem:align} we have $D_n^{q^j}K_j(T_{n+j})=D_{n+j}$, so evaluating at $S=D_n^{-1}$ gives
\begin{equation}\label{eq:Eeval}
    E_{i,r,n}\bigl(D_n^{-1}\bigr)=\sum_{j=1}^{g}B_{i,r,n+j}.
\end{equation}
Thus $E_{i,r,n}(D_n^{-1})$ is the part of the error \eqref{eq:tail} coming from the indices $n+1,\ldots,n+g$, which we call the early errors. In a product of early errors with indices $n+j_1,\ldots,n+j_\ell$, the exponent of $S$ is the weight $q^{j_1}+\cdots+q^{j_\ell}$. The possible weights of products of at most $D$ early errors form the set
\begin{equation}\label{eq:Gamma}
    \Gamma_g=\Bigl\{\sum_{j=1}^{g}m_jq^j:\ m_j\in\bbN,\ 1\leq\sum_{j=1}^gm_j\leq D\Bigr\}.
\end{equation}
Each element of $\Gamma_g$ is a sum of at most $D$ powers chosen among $q,\ldots,q^g$, so $|\Gamma_g|\leq Dg^D$.

Let $P(\XX,Y)=\sum_{b=0}^{B}P_b(\XX)Y^b$ be a polynomial in $\XX=(X_1,\ldots,X_t)$ and $Y$ with coefficients in $\OB_K$, of total degree at most $D$ in $\XX$. Let $\mathcal{A}\subseteq\OB_K$ be the finite set consisting of $\theta$ and the coefficients of $P$, $Q$ and $N_1,\ldots,N_t$. Let $\OB=A[\mathcal{A}]$, with basis $\eta_1,\ldots,\eta_m$ over $A$ and the spaces $V(\mu_0)$ of Section~\ref{subsec:order}. For a multi-index $\multi=(a_1,\ldots,a_t)\in\bbN^t$ we write $|\multi|=a_1+\cdots+a_t$ and $\XX^\multi=X_1^{a_1}\cdots X_t^{a_t}$, and $[S^W]$ denotes the coefficient of $S^W$.

The following lemma is the main computation of this section. It says that, after multiplication by $C_r$, the part of weight $W$ of the expansion of $P_b^{(r)}$ around the approximants is a combination of the quantities $K_{W,r}(n)\XX^\multi(\theta^\mu\eta_l)^{q^r}$, with coefficients that do not depend on $r$. These quantities will be the rows of our matrices, and the independence of the coefficients from $r$ is what allows the cofactor vector \eqref{eq:cofactor} to cancel them.

\begin{lemma}[Coefficient expansion]\label{lem:coef}
    Let $L\geq 0$ and, for $0\leq b\leq B$, let $f_b\in\Fq[U]$ have degree at most $L$. There is an integer $\mu_0=O(g+L)$, depending only on $D$, $g$, $L$ and the fixed data, with the following property. For all $W\in\Gamma_g$ and $0\leq b\leq B$, there exist elements $a_{W,b,\multi,\mu,l}(n)\in K$, independent of $r$, such that
    \begin{multline}\label{eq:coefexp}
        C_r\,f_b(\theta)^{q^r}\,[S^W]\Bigl(P_b^{(r)}\bigl(\XX+\EE_{r,n}(S)\bigr)-P_b^{(r)}(\XX)\Bigr)\\
        =K_{W,r}(n)\sum_{|\multi|<D}\ \sum_{\mu=0}^{\mu_0}\sum_{l=1}^{m}
        a_{W,b,\multi,\mu,l}(n)\,\XX^\multi\,(\theta^\mu\eta_l)^{q^r}
    \end{multline}
    as polynomials in $\XX$, for every $0\leq r\leq d$ and every sufficiently large $n$. Moreover, every nonzero coefficient satisfies
    \begin{equation}\label{eq:scalarheight}
        v\bigl(a_{W,b,\multi,\mu,l}(n)\bigr)=O_{g,L}(q^n)
    \end{equation}
    in absolute value.
\end{lemma}

\begin{proof}
    We expand each monomial of $P_b^{(r)}(\XX+\EE_{r,n}(S))-P_b^{(r)}(\XX)$ by the binomial theorem in every variable. The subtraction removes the term without errors. Every remaining term is a binomial coefficient in $\Fq$, times the $q^r$-th power of a coefficient of $P_b$, times a monomial $\XX^\multi$ with $|\multi|<D$, times a product of between one and $D$ of the polynomials $E_{i,r,n}(S)$. To extract the coefficient of $S^W$, we choose one summand from each of these polynomials, with indices $j_1,\ldots,j_\ell$ such that $q^{j_1}+\cdots+q^{j_\ell}=W$.

    We now examine how such a product depends on $r$. Write $R_i^{(r)}=N_i^{(r)}/Q^{(r)}$. For each $j\leq g$, at most $D$ of the selected summands have index $j$, so multiplication by $C_r$ cancels all the denominators $Q^{(r)}(T_{n+j})$. What remains is $\theta^{-\Lambda_n}$ times exactly $Dg$ factors, each of the form $N_i^{(r)}(T_{n+j})$ or $Q^{(r)}(T_{n+j})$. Each of these factors is a sum of terms $c^{q^r}T_{n+j}^e$, where $c\in\mathcal{A}$ and the power $T_{n+j}^e$ does not depend on $r$. Next, by Lemma~\ref{lem:carry}, the product of the factors $K_r(T_{n+j_i})$ equals $K_{W,r}(n)\,\mathcal{C}_n(\theta^{q^r})$, where $\mathcal{C}_n$ has degree at most $D$ and coefficients independent of $r$. Finally, $f_b(\theta)^{q^r}$ is an $\Fq$-linear combination of the powers $(\theta^e)^{q^r}$ with $e\leq L$.

    After expanding all these products, every term has the form
    \begin{equation*}
        (\text{a scalar independent of } r)\cdot K_{W,r}(n)\cdot\XX^\multi\cdot c^{q^r},
    \end{equation*}
    where $c$ is a product of at most $1+Dg+D+L$ elements of $\mathcal{A}$. Here the scalar collects the binomial coefficient, the factors $\alpha_i^{q^{n+j}}$ and $K_j(T_{n+j})^{-1}$ from \eqref{eq:Epoly}, the powers of the $T_{n+j}$, the factor $\theta^{-\Lambda_n}$ and a coefficient of $\mathcal{C}_n$. By Section~\ref{subsec:order}, the element $c$ lies in $V(\mu_0)$ with $\mu_0=c_\mathcal{A}(1+Dg+D+L)$, and by \eqref{eq:frobcoords} its power $c^{q^r}$ is an $\Fq$-linear combination of the elements $(\theta^\mu\eta_l)^{q^r}$, with coefficients independent of $r$. Collecting terms gives \eqref{eq:coefexp}.

    For the estimate \eqref{eq:scalarheight}, note that each coefficient $a_{W,b,\multi,\mu,l}(n)$ is a sum of a bounded number of products of a bounded number of the factors listed above, where the bounds do not depend on $n$. The coefficients of $\mathcal{C}_n$ have denominators that are products of at most $D$ factors $T_{n+j}-\theta$ with $1\leq j\leq g+D$. Therefore the nonzero element
    \begin{equation}\label{eq:scalarclearing}
        \mathcal{L}_n=\theta^{\Lambda_n}\prod_{j=1}^{g}K_j(T_{n+j})^D\prod_{j=1}^{g+D}(T_{n+j}-\theta)^D\in A
    \end{equation}
    satisfies $\mathcal{L}_na_{W,b,\multi,\mu,l}(n)\in\OB_K$, and $\deg_\theta\mathcal{L}_n=O_g(q^n)$. At every $k$-embedding $\sigma$ of $K$, each of the factors listed above has valuation at least $-O_{g,L}(q^n)$, and so does the coefficient by the ultrametric inequality. Lemma~\ref{lem:norm} with $J=\mathcal{L}_n$ then gives the upper bound $v(a_{W,b,\multi,\mu,l}(n))\leq O_{g,L}(q^n)$ for nonzero coefficients, while the lower bound at the identity embedding gives $v(a_{W,b,\multi,\mu,l}(n))\geq-O_{g,L}(q^n)$.
\end{proof}

\begin{remark}
    The number of quantities $K_{W,r}(n)\XX^\multi(\theta^\mu\eta_l)^{q^r}$ appearing in \eqref{eq:coefexp}, as $W$ ranges over $\Gamma_g$, is at most
    \begin{equation*}
        |\Gamma_g|\binom{t+D-1}{t}m(\mu_0+1)=O\bigl((g+L)^{D+1}\bigr).
    \end{equation*}
    It grows polynomially in $g$ and $L$, whereas the weights in $\Gamma_g$ grow exponentially in $g$. This comparison between polynomial growth and exponential growth is what drives both proofs.
\end{remark}

\section{Proof of Theorem~\ref{thm:independence-criterion}}\label{sec:criterion}
In this section we prove Theorem~\ref{thm:independence-criterion}. We keep the notation of Section~\ref{sec:prelim}, so $x_i=S_{\alpha_i}(R_i)$ for $1\leq i\leq t$, with normalized data $\alpha_i\in\OB_K$, $R_i=N_i/Q$, $N_i\in\OB_K[T]$ and $Q\in A[T]$. We first note that algebraic independence over $k$ and over $\overline{k}$ are equivalent, because $\overline{k}(x_1,\ldots,x_t)$ is algebraic over $k(x_1,\ldots,x_t)$ and therefore both fields have the same transcendence degree over $k$. We may therefore work over $\overline{k}$ throughout.

\subsection{The idea of the proof in a simple case}\label{subsec:idea}

Before giving the proof in general, we explain its main idea on the simplest example, the value $x=e_C(1)=\sum_{h\geq 0}D_h^{-1}$. Its transcendence is of course classical \cite{wade1941}, and the point here is only to see how the tools of Sections~\ref{sec:prelim} and~\ref{sec:matrix} fit together.

\paragraph{The Liouville argument and its limit.}
Let $X_n=\sum_{h=0}^{n}D_h^{-1}$ be the $n$-th partial sum. Since every $D_h$ with $h\leq n$ divides $D_n$, we have $D_nX_n\in A$, and by \eqref{eq:Dprod} the error satisfies
\begin{equation*}
    v(x-X_n)=v\bigl(D_{n+1}^{-1}\bigr)=(n+1)q^{n+1}.
\end{equation*}
Suppose that $P(x)=0$ for a nonzero polynomial $P\in A[X]$ of degree $D$. The elements $X_n$ are pairwise distinct, so $P(X_n)\neq 0$ for all large $n$. On the one hand, $D_n^DP(X_n)$ is a nonzero element of $A$, so $v(P(X_n))\leq D\,nq^n$. On the other hand, $P(X_n)=P(X_n)-P(x)$ is divisible by $X_n-x$ with a bounded cofactor, so $v(P(X_n))\geq(n+1)q^{n+1}-O(1)$. Comparing the two estimates gives
\begin{equation*}
    (n+1)q^{n+1}-O(1)\leq D\,nq^n,
\end{equation*}
which is impossible for large $n$ as soon as $D\leq q$. This argument therefore shows that $x$ is not algebraic of degree at most $q$ over $k$, but it says nothing about relations of higher degree. The gain coming from the approximation is a factor of about $q$ in the exponent, while the cost of a relation of degree $D$ is a factor of $D$. For $q=2$ it only excludes relations of degree at most two.

\paragraph{Cancelling the first errors.}
To improve the gain, we combine the Frobenius powers $x,x^q,\ldots,x^{q^{g-1}}$. Let $X_r$ be the approximant of $x^{q^r}$ defined in \eqref{eq:approximants}, with $\alpha=1$ and $R=1$. By \eqref{eq:tail}, for any coefficients $c_0,\ldots,c_{g-1}\in k$,
\begin{equation*}
    \sum_{r=0}^{g-1}c_r\bigl(x^{q^r}-X_r\bigr)=\sum_{h>n}\frac{\mathcal{P}_n(T_h)}{D_h},
    \qquad
    \mathcal{P}_n(T)=\sum_{r=0}^{g-1}c_rK_r(T).
\end{equation*}
Since $K_r$ is monic of degree $r$, every polynomial of degree less than $g$ can be written in this form, and we may take
\begin{equation*}
    \mathcal{P}_n(T)=\prod_{j=1}^{g-1}\bigl(T-T_{n+j}\bigr).
\end{equation*}
Then the terms with $n<h<n+g$ vanish, and the error begins at the index $n+g$. Its leading term has valuation
\begin{equation*}
    v\bigl(\mathcal{P}_n(T_{n+g})\bigr)+v\bigl(D_{n+g}^{-1}\bigr)=-(g-1)q^{n+g}+(n+g)q^{n+g}=(n+1)q^{n+g},
\end{equation*}
so the gain has improved from $(n+1)q^{n+1}$ to $(n+1)q^{n+g}$, that is, by the factor $q^{g-1}$. The price is that the coefficients $c_r$ are no longer bounded. They are polynomials in the $T_{n+j}$, and their degrees are of order $q^{n+g}$. For fixed $g$ this is $O(q^n)$, which is negligible compared with the denominators of size $nq^n$.

This construction is a special case of Lemma~\ref{lem:matrix}. Consider the $g\times g$ matrix with entries $K_r(T_{n+j})$, for $1\leq j\leq g$ and $0\leq r<g$. Its rows form $g$ blocks of size one, with weights $q,q^2,\ldots,q^g$, and the normalized entries $\theta^{-rq^{n+j}}K_r(T_{n+j})$ tend to $1$. The cofactor vector of the last row annihilates the rows $j<g$. This says exactly that $\sum_rc'_rK_r(T)$ vanishes at $T_{n+1},\ldots,T_{n+g-1}$, so it is a multiple of $\mathcal{P}_n$. The normalization by $\theta^{-C_n^*}$ in Lemma~\ref{lem:matrix} is what keeps the coefficients bounded, and the determinant is a Vandermonde determinant in the $T_{n+j}$, which is why its normalized limit is nonzero.

\paragraph{From the example to the general proof.}
For a relation $P(x)=0$ of degree $D$, we apply the same idea to the twisted relations $P^{(r)}(x^{q^r})=0$ and form the combination \eqref{eq:critaux}. Three new difficulties appear, and each is handled by one of the tools of the previous sections. First, the expansion of $P^{(r)}$ around the approximants produces products of up to $D$ errors. The carrying identity of Lemma~\ref{lem:carry} groups these products by their weight, and the coefficient expansion of Lemma~\ref{lem:coef} shows that the terms of a given weight span a space of dimension polynomial in $g$. Second, the multipliers in front of the errors now depend on the approximants and on the algebraic coefficients. This is why the matrix of Lemma~\ref{lem:matrix} has larger blocks, whose limits are the independent elements $\xx^\multi\theta^\mu\eta_l$. Third, we must make sure that some term survives the cancellation. This is the role of the top coefficient of Lemma~\ref{lem:taylor} and of statement~(2) of Theorem~\ref{thm:independence-criterion}.

The final comparison has the same shape as in the example. The surviving term has valuation of about $W_*\,nq^n$ with $W_*$ of order $q^g$, while the denominator has degree of about $[K:k]\,D\,m_g\,nq^n$, where the number $m_g$ of columns grows only polynomially in $g$. Since an exponential eventually beats a polynomial, a large enough cutoff $g$ gives the contradiction.

\subsection{From kernel relations to algebraic relations}

We begin with the implication from statement~(1) to statement~(2), which follows directly from the identity \eqref{eq:tail}. Suppose that there are elements $c_{i,r}\in\overline{k}$, not all zero and only finitely many nonzero, such that
\begin{equation*}
    \sum_{i,r}c_{i,r}F_{i,r}(h)=0
\end{equation*}
for every sufficiently large $h$. Let $d$ be an integer with $c_{i,r}=0$ for $r>d$, and choose $n$ so large that the identity holds for all $h>n$. Dividing the identity by $D_h$, summing over $h>n$ and using \eqref{eq:tail}, we obtain
\begin{equation}\label{eq:affine}
    \sum_{i,r}c_{i,r}\,x_i^{q^r}=\sum_{i,r}c_{i,r}\,X_{i,r}\in\overline{k}.
\end{equation}
The polynomial $\sum_{i,r}c_{i,r}X_i^{q^r}$ is nonzero, because distinct pairs $(i,r)$ give distinct monomials. Subtracting the constant on the right of \eqref{eq:affine}, we obtain a nonzero polynomial over $\overline{k}$ that vanishes at $(x_1,\ldots,x_t)$. Hence algebraic independence implies statement~(2). We also record that this argument produces an affine relation of the form \eqref{eq:affine} whenever statement~(2) fails. This will be used in the proof of Corollary~\ref{cor:trdeg}.

\subsection{The top coefficient of a relation}

For the converse we need a property of polynomials in characteristic $p$. It allows us to locate a coefficient of the error expansion that is directly related to the sequences $F_{i,r}$.

\begin{lemma}\label{lem:taylor}
    Let $P\in\overline{k}[\XX]$ be nonconstant, and let $F(\XX,\YY)=P(\XX+\YY)-P(\XX)$, where $\XX$ and $\YY$ are $t$-tuples of indeterminates. Let $m$ be the total degree of $F$ in $\XX$, and let $f_\multi(\YY)$ be the coefficient of $\XX^\multi$ in $F$. Then for every $\multi$ with $|\multi|=m$, there are elements $c_{i,j}\in\overline{k}$, finitely many of them nonzero, such that
    \begin{equation}\label{eq:additive}
        f_\multi(\YY)=\sum_{i=1}^{t}\sum_{j\geq 0}c_{i,j}\,Y_i^{p^j}.
    \end{equation}
\end{lemma}

\begin{proof}
    For a third $t$-tuple of indeterminates $\mathbf{Z}$, we have the identity
    \begin{equation*}
        F(\XX,\YY+\mathbf{Z})=F(\XX,\YY)+F(\XX+\YY,\mathbf{Z}).
    \end{equation*}
    Replacing $\XX$ by $\XX+\YY$ does not change the homogeneous part of degree $m$ in $\XX$, so comparing the coefficients of $\XX^\multi$ with $|\multi|=m$ on both sides gives $f_\multi(\YY+\mathbf{Z})=f_\multi(\YY)+f_\multi(\mathbf{Z})$. Thus $f_\multi$ is additive. Setting all but one variable equal to zero shows that $f_\multi$ is a sum of additive polynomials in one variable each. Additivity forces the constant term to vanish. If an additive polynomial in one variable contained a monomial $Y^e$ with $e$ not a power of $p$, then some binomial coefficient $\binom{e}{j}$ with $0<j<e$ would be nonzero modulo $p$, by Lucas' theorem, and the mixed term $Y^jZ^{e-j}$ would survive in $f(Y+Z)-f(Y)-f(Z)$. Hence only powers $Y^{p^j}$ occur.
\end{proof}

\subsection{Setting up the proof of the converse}

Assume now that statement~(2) holds, and suppose, to obtain a contradiction, that $x_1,\ldots,x_t$ are algebraically dependent over $\overline{k}$. Among all nonzero polynomials $P\in\overline{k}[\XX]$ with $P(x_1,\ldots,x_t)=0$, we choose one of minimal total degree $D\geq 1$. We enlarge $K$ so that it contains the coefficients of $P$, and we multiply $P$ by a nonzero element of $A$ so that its coefficients lie in $\OB_K$. By the minimality of $D$,
\begin{equation}\label{eq:lowermonomials}
    \text{the elements } \xx^\multi \text{ with } |\multi|<D \text{ are linearly independent over } \overline{k},
\end{equation}
where $\xx=(x_1,\ldots,x_t)$. Indeed, a nontrivial linear relation between them would be a nonzero polynomial relation of degree less than $D$.

Let $F(\XX,\YY)=P(\XX+\YY)-P(\XX)$. This polynomial is nonzero, since $F(0,\YY)=P(\YY)-P(0)$ and $P$ is nonconstant. Choose $\multi_0$ such that $f_{\multi_0}\neq 0$ and $|\multi_0|$ is the total degree of $F$ in $\XX$. By Lemma~\ref{lem:taylor}, $f_{\multi_0}$ has the form \eqref{eq:additive}. Every exponent $p^j$ with $c_{i,j}\neq 0$ satisfies $p^j\leq D$, since $F$ has total degree at most $D$. Write $j=b+f\ell$ with $0\leq b<f$ and $\ell\geq 0$, recalling that $q=p^f$. We fix a residue $b$ such that $c_{i,b+f\ell}\neq 0$ for some $i$ and $\ell$. Let $g$ be an integer larger than every $\ell$ with $c_{i,b+f\ell}\neq 0$ for some $i$. We will impose a further lower bound on $g$ at the end of the proof. We put
\begin{equation*}
    W_*=p^bq^g.
\end{equation*}
This weight belongs to $\Gamma_g$, because if $c_{i,b+f\ell}\neq 0$ then $W_*$ is the sum of $p^{b+f\ell}\leq D$ copies of $q^{g-\ell}$, and $1\leq g-\ell\leq g$.

\subsection{The coefficient of weight \texorpdfstring{$W_*$}{W*}}

We now compute the coefficient of $S^{W_*}$ in $f_{\multi_0}(\EE_{0,n}(S))$, and we show that it is governed by the sequences $F_{i,r}$. This is the step where statement~(2) enters. Consider a term $c_{i,j}E_{i,0,n}(S)^{p^j}$ of $f_{\multi_0}(\EE_{0,n}(S))$, with $j=b'+f\ell'$ and $0\leq b'<f$. Since raising to the power $p^j$ is additive, this term is a sum of monomials of degree $p^jq^{j'}=p^{b'}q^{\ell'+j'}$ in $S$, for $1\leq j'\leq g$. By uniqueness of the expansion in base $q$, such a degree equals $W_*=p^bq^g$ only if $b'=b$ and $j'=g-\ell'$. Hence
\begin{equation*}
    [S^{W_*}]f_{\multi_0}\bigl(\EE_{0,n}(S)\bigr)
    =\sum_{i,\ell}c_{i,b+f\ell}
    \left(\frac{\alpha_i^{q^{n+g-\ell}}R_i(T_{n+g-\ell})}{K_{g-\ell}(T_{n+g-\ell})}\right)^{p^bq^\ell}.
\end{equation*}
By \eqref{eq:twist-eval}, the $q^\ell$-th power of the numerator is $\alpha_i^{q^{n+g}}R_i^{(\ell)}(T_{n+g})$. By \eqref{eq:Kcompose}, the $q^\ell$-th power of the denominator is $K_{g-\ell}^{(\ell)}(T_{n+g})=K_g(T_{n+g})/K_\ell(T_{n+g})$. We therefore obtain
\begin{equation}\label{eq:highweight}
    [S^{W_*}]f_{\multi_0}\bigl(\EE_{0,n}(S)\bigr)
    =\frac{1}{K_g(T_{n+g})^{p^b}}
    \left(\sum_{i,\ell}c_{i,b+f\ell}^{1/p^b}\,F_{i,\ell}(n+g)\right)^{p^b}.
\end{equation}
The roots $c_{i,b+f\ell}^{1/p^b}$ exist in $\overline{k}$ because $\overline{k}$ is perfect, and they are not all zero. The sum inside the parentheses is therefore a nontrivial linear combination over $\overline{k}$ of the sequences $F_{i,\ell}$, evaluated at $n+g$. By statement~(2), this combination does not vanish for all large $n$. Hence \eqref{eq:highweight} is nonzero for infinitely many $n$.

\subsection{The cancellation matrix}

We now apply the constructions of Section~\ref{sec:matrix} with $B=0$, $P_0=P$, $L=0$ and $f_0=1$. Let $\mathcal{A}$, $\OB=A[\mathcal{A}]$, its basis $\eta_1,\ldots,\eta_m$ and the integer $\mu_0$ be as in Lemma~\ref{lem:coef}. Let $\Gamma_g^*$ be the set of weights $W\in\Gamma_g$ with $W\leq W_*$. We consider the rows indexed by the quadruples
\begin{equation*}
    y=(W,\multi,\mu,l),\qquad
    W\in\Gamma_g^*,\quad |\multi|<D,\quad 0\leq\mu\leq\mu_0,\quad 1\leq l\leq m,
\end{equation*}
and we write $m_g$ for their number. By the remark at the end of Section~\ref{sec:matrix}, we have $m_g=O(g^{D+1})$. We take $d=m_g-1$ as the largest Frobenius exponent, and we define the square matrix $M_n$ with columns indexed by $0\leq r\leq d$ and entries
\begin{equation}\label{eq:criterionmatrix}
    (M_n)_{(W,\multi,\mu,l),r}=K_{W,r}(n)\,\XX_r^\multi\,(\theta^\mu\eta_l)^{q^r}.
\end{equation}

We order the rows into blocks of increasing weight $W$. By \eqref{eq:KWlimit} and Lemma~\ref{lem:tailbound},
\begin{equation*}
    \theta^{-rWq^n}(M_n)_{(W,\multi,\mu,l),r}\longrightarrow(\xx^\multi\theta^\mu\eta_l)^{q^r}.
\end{equation*}
Within each block, the limiting elements $\xx^\multi\theta^\mu\eta_l$ are linearly independent over $\Fq$. Indeed, consider a relation $\sum\eps_{\multi,\mu,l}\,\xx^\multi\theta^\mu\eta_l=0$ with $\eps_{\multi,\mu,l}\in\Fq$. Grouping it according to $\multi$, we obtain a linear relation between the monomials $\xx^\multi$ with coefficients $\sum_{\mu,l}\eps_{\multi,\mu,l}\theta^\mu\eta_l\in\overline{k}$. By \eqref{eq:lowermonomials} these coefficients vanish, and since $\eta_1,\ldots,\eta_m$ is a basis of $\OB$ over $A$, every $\eps_{\multi,\mu,l}$ is zero. Therefore Lemma~\ref{lem:matrix} applies to $M_n$, and its normalizing exponent satisfies $C_n^*=O_g(q^n)$.

Next we choose the row that will survive. By Lemma~\ref{lem:coef} with $r=0$ and $W=W_*$, and since $K_{W_*,0}(n)=1$, the coefficient of $\XX^{\multi_0}$ in
\begin{equation*}
    C_0\,[S^{W_*}]\bigl(P(\XX+\EE_{0,n}(S))-P(\XX)\bigr)=C_0\sum_{\multi}[S^{W_*}]f_\multi\bigl(\EE_{0,n}(S)\bigr)\XX^\multi
\end{equation*}
is equal to $\sum_{\mu,l}a_{W_*,0,\multi_0,\mu,l}(n)\,\theta^\mu\eta_l$. By \eqref{eq:highweight} and since $C_0\neq 0$, this is nonzero for infinitely many $n$. For each such $n$ at least one of the finitely many coefficients $a_{W_*,0,\multi_0,\mu,l}(n)$ is nonzero. We fix a pair $(\mu_*,l_*)$ for which this happens for infinitely many $n$, and from now on we let $n$ run through this infinite set of integers. We write $y_*=(W_*,\multi_0,\mu_*,l_*)$ and $a_*(n)=a_{W_*,0,\multi_0,\mu_*,l_*}(n)$. By \eqref{eq:scalarheight},
\begin{equation}\label{eq:selectedheight}
    v\bigl(a_*(n)\bigr)=O_g(q^n).
\end{equation}
Let $c'=(c'_r)_{0\leq r\leq d}$ be the normalized cofactor vector of the row $y_*$, as in \eqref{eq:cofactor}. It annihilates every row $y\neq y_*$, and
\begin{equation}\label{eq:critnonzero}
    \sum_rc'_r(M_n)_{y_*,r}\longrightarrow\lambda\neq 0.
\end{equation}

\subsection{The auxiliary number}

We consider the algebraic number
\begin{equation}\label{eq:critaux}
    z_n=-\sum_{r=0}^{d}c'_r\,C_r\,P^{(r)}(\XX_r)\in K.
\end{equation}
By \eqref{eq:twist-eval}, we have $P^{(r)}(\xx^{q^r})=P(\xx)^{q^r}=0$, where $\xx^{q^r}$ is taken componentwise. Writing $\Delta_r=\xx^{q^r}-\XX_r$ for the vector of errors, we therefore have
\begin{equation*}
    z_n=\sum_{r=0}^{d}c'_r\,C_r\Bigl(P^{(r)}(\XX_r+\Delta_r)-P^{(r)}(\XX_r)\Bigr).
\end{equation*}
By \eqref{eq:tail}, each coordinate of $\Delta_r$ is the sum of the errors $B_{i,r,h}$ with $h>n$. We expand the difference by the binomial theorem and sort the resulting products of errors into two groups.

The first group consists of the products of early errors of weight at most $W_*$. By \eqref{eq:Eeval}, their total contribution is
\begin{equation*}
    \sum_{W\in\Gamma_g^*}D_n^{-W}\sum_rc'_r\,C_r\,[S^W]\Bigl(P^{(r)}\bigl(\XX_r+\EE_{r,n}(S)\bigr)-P^{(r)}(\XX_r)\Bigr).
\end{equation*}
By Lemma~\ref{lem:coef}, the inner expression is $\sum_{\multi,\mu,l}a_{W,0,\multi,\mu,l}(n)\sum_rc'_r(M_n)_{(W,\multi,\mu,l),r}$. All rows except $y_*$ are annihilated, so the first group contributes exactly
\begin{equation}\label{eq:critmain}
    D_n^{-W_*}\,a_*(n)\sum_rc'_r(M_n)_{y_*,r}.
\end{equation}
By \eqref{eq:Dprod}, \eqref{eq:selectedheight} and \eqref{eq:critnonzero}, its valuation is $W_*nq^n+O_g(q^n)$.

The second group consists of all other products. Such a product involves between one and $D$ errors $B_{i,r,h}$ with indices $h=n+j$, $j\geq 1$, and its weight $\sum q^j$ is at least $W_*+1$. Indeed, either all its indices are early and its weight is an element of $\Gamma_g$ larger than $W_*$, or one of its indices satisfies $j\geq g+1$, in which case the weight is at least $q^{g+1}>p^bq^g=W_*$. The other factors of the product, namely the approximants, the coefficients of $P^{(r)}$, the multipliers $C_r$ and the cofactors $c'_r$, are bounded. By \eqref{eq:tailbound}, the valuation of the product is therefore at least
\begin{equation*}
    (n+1-c_d)\,(W_*+1)\,q^n-O_g(1).
\end{equation*}
For large $n$ this is larger than the valuation of \eqref{eq:critmain}. The bound \eqref{eq:tailbound} also shows that the sums over all products converge, since there are at most $D$ error indices in each product and finitely many products of bounded weight, so these terms may be regrouped freely. By the ultrametric inequality, we conclude that
\begin{equation}\label{eq:critval}
    z_n\neq 0
    \qquad\text{and}\qquad
    v(z_n)=W_*nq^n+O_g(q^n)
\end{equation}
for all large $n$ in our infinite set.

\subsection{The arithmetic contradiction}

It remains to bound the denominator of $z_n$. By Lemma~\ref{lem:denom}, the element $B_n=G_n^D\theta^{\Lambda_n}\in A$ has the property that $B_n$ times any entry of $M_n$ lies in $\OB_K$, and so does $B_n\,C_r\,P^{(r)}(\XX_r)$. This uses that the approximant monomials have degree at most $D$, that $K_{W,r}(n)\in A$, that $\theta^\mu\eta_l$ and the coefficients of $P$ lie in $\OB_K$, and that the denominator of $C_r$ divides $\theta^{\Lambda_n}$. Each cofactor is a determinant of size $m_g-1$, and $c'_r$ is such a cofactor times $\theta^{-C_n^*}$. Hence
\begin{equation*}
    J_n=B_n^{m_g}\,\theta^{C_n^*}\in A
\end{equation*}
satisfies $J_nz_n\in\OB_K$. By \eqref{eq:Gdegree} and the estimates $\Lambda_n=O_g(q^n)$ and $C_n^*=O_g(q^n)$,
\begin{equation}\label{eq:critJdegree}
    \deg_\theta J_n=D\,m_g\,nq^n+O_g(q^n).
\end{equation}
At every $k$-embedding $\sigma$ of $K$, the conjugate approximants converge by Lemma~\ref{lem:tailbound}, the multipliers $C_r$ lie in $k$, and the conjugate normalized cofactors are bounded by the last assertion of Lemma~\ref{lem:matrix}, which does not require any independence. Hence $\sigma(z_n)$ is bounded independently of $n$. Lemma~\ref{lem:norm} gives
\begin{equation}\label{eq:critnorm}
    v(z_n)\leq[K:k]\,D\,m_g\,nq^n+O_g(q^n).
\end{equation}

We now choose $g$. The field $K$, the relation $P$, its degree $D$, the residue $b$ and the order $\OB$ were all fixed before $g$, and $m_g=O(g^{D+1})$ grows polynomially in $g$, while $W_*=p^bq^g$ grows exponentially. We may therefore choose $g$ so large that
\begin{equation*}
    W_*>[K:k]\,D\,m_g.
\end{equation*}
For this $g$, dividing \eqref{eq:critval} and \eqref{eq:critnorm} by $nq^n$ and letting $n$ tend to infinity in our infinite set gives $W_*\leq[K:k]\,D\,m_g$, a contradiction. Hence $x_1,\ldots,x_t$ are algebraically independent over $\overline{k}$. This completes the proof of Theorem~\ref{thm:independence-criterion}. \qed

\section{Proof of Theorem~\ref{thm:period-independence}}\label{sec:period}
In this section we prove Theorem~\ref{thm:period-independence}. The strategy is the same as in Section~\ref{sec:criterion}, but the surviving term now comes from the product expansion of the period instead of from a high-weight exponential error. We cancel all early exponential errors together with the first coefficients of this product expansion, and we keep the first coefficient of the product that cannot be cancelled.

\subsection{The normalized reciprocal period}

Recall from the introduction that we fix a $(q-1)$-st root $\rho\in\overline{k}$ of $-\theta$ and take the Carlitz period
\begin{equation*}
    \widetilde{\pi}=\theta\rho\prod_{h=1}^{\infty}\bigl(1-\theta^{1-q^h}\bigr)^{-1}.
\end{equation*}
That this element generates the kernel of $e_C$ is classical, see \cite{goss1996} and \cite[Section~1.1.2]{pellarin2017}.\footnote{The formalization described in Section~\ref{sec:formal} contains a complete proof that $e_C(\widetilde{\pi})=0$ and that the kernel of $e_C$ is equal to $A\widetilde{\pi}$.} We define the normalized reciprocal period
\begin{equation}\label{eq:H}
    H=\prod_{h=1}^{\infty}\bigl(1-\theta^{1-q^h}\bigr)\in k_\infty.
\end{equation}
Each factor has valuation zero, and its difference from $1$ has valuation $q^h-1$, which tends to infinity. Hence the product converges and $v(H)=0$. Since $\widetilde{\pi}=\theta\rho/H$ with $\theta\rho\in\overline{k}$ nonzero, the fields $\overline{k}(\widetilde{\pi})$ and $\overline{k}(H)$ coincide. It therefore suffices to prove Theorem~\ref{thm:period-independence} for $H$ in place of $\widetilde{\pi}$. We deduce it from the following statement.

\begin{proposition}\label{prop:period}
    Let $t\geq 0$, and let $x_1,\ldots,x_t$ be Carlitz factorial series values that are algebraically independent over $\overline{k}$. Then $x_1,\ldots,x_t,H$ are algebraically independent over $\overline{k}$.
\end{proposition}

For $t=0$ the proposition says that $H$, and therefore $\widetilde{\pi}$, is transcendental over $k$. Our argument thus contains a proof of the transcendence of the Carlitz period, first established by Wade \cite{wade1941}.

\begin{proof}[Proof of Theorem~\ref{thm:period-independence}, assuming Proposition~\ref{prop:period}]
    Suppose that $\widetilde{\pi}$ is algebraic over the field $\mathcal{E}$. Then so is $H$, since $\theta\rho\in\overline{k}\subseteq\mathcal{E}$. A polynomial relation witnessing this involves only finitely many coefficients, so there are finitely many Carlitz factorial series values $x_1,\ldots,x_t$ such that $H$ is algebraic over $\overline{k}(x_1,\ldots,x_t)$. Choose a maximal subfamily of these values that is algebraically independent over $\overline{k}$. Every $x_i$ is algebraic over the field generated by this subfamily, so $H$ is algebraic over it as well. This contradicts Proposition~\ref{prop:period}.
\end{proof}

The remainder of this section is devoted to the proof of Proposition~\ref{prop:period}.

\subsection{The coefficients of the period product}

We use a formal version of the tail of the product \eqref{eq:H}. Let $U$ and $s$ be independent indeterminates, and consider
\begin{equation*}
    \Pi_U(s)=\prod_{j=0}^{\infty}\bigl(1-Us^{q^j}\bigr)\in\Fq[U][[s]].
\end{equation*}
For integers $b,l\geq 0$, let $f_{b,l}(U)\in\Fq[U]$ be the coefficient of $s^l$ in $\Pi_U(s)^b$. Then $f_{b,0}=1$, and $f_{b,l}(0)=0$ for $l\geq 1$. For $b=0$, all coefficients with $l\geq 1$ vanish.

\begin{lemma}\label{lem:periodcoeff}
    For $b\geq 1$ and $l\geq 1$,
    \begin{equation}\label{eq:coeffdegree}
        \deg_Uf_{b,l}\leq b\bigl(1+\lfloor\log_ql\rfloor\bigr).
    \end{equation}
    Let $B\geq 1$, let $I_+\subseteq\{1,\ldots,B\}$ be a set containing $B$, and let $L\geq 1$. Then there exists a least positive integer $\nu$ such that $\deg_Uf_{b,\nu}>L$ for some $b\in I_+$, and it satisfies
    \begin{equation}\label{eq:nu}
        q^{\lfloor L/B\rfloor}\leq\nu\leq B\,\frac{q^{L+1}-1}{q-1}.
    \end{equation}
\end{lemma}

\begin{proof}
    Only the factors with $q^j\leq l$ contribute to the coefficient of $s^l$. There are $1+\lfloor\log_ql\rfloor$ such factors, and each factor $(1-Us^{q^j})^b$ has degree $b$ in $U$. This proves \eqref{eq:coeffdegree}. In particular, if $l<q^{\lfloor L/B\rfloor}$, then $1+\lfloor\log_ql\rfloor\leq\lfloor L/B\rfloor$, and every $f_{b,l}$ with $b\leq B$ has degree at most $L$. This gives the lower bound in \eqref{eq:nu}.

    For the upper bound, we look for a coefficient of degree $B(L+1)$ in $U$ in the power $\Pi_U(s)^B$. Such a monomial arises by choosing, from the $B$ copies of the product, $B(L+1)$ factors of the form $-Us^{q^j}$, and each index $j$ can be chosen at most $B$ times. The smallest possible degree in $s$ is obtained by choosing all $B$ copies of each of the indices $0,1,\ldots,L$, since replacing a chosen index by a larger one strictly increases the degree in $s$. This choice is unique, so the coefficient of $U^{B(L+1)}s^{B(1+q+\cdots+q^L)}$ is $(-1)^{B(L+1)}\neq 0$. Since $B(L+1)>L$ and $B\in I_+$, this proves the existence of $\nu$ and the upper bound.
\end{proof}

We now split the product \eqref{eq:H} at a point depending on $n$. For $n\geq 1$, let
\begin{equation*}
    m_n=n+\lfloor\log_qn\rfloor-1
    \qquad\text{and}\qquad
    M=q^{m_n+1}.
\end{equation*}
These integers satisfy
\begin{equation}\label{eq:Mbound}
    \frac{nq^n}{q}<M\leq nq^n.
\end{equation}
The scale $M$ is chosen so that the errors of the period product are comparable to those of the factorial series, which are of size $nq^n$ by \eqref{eq:Dprod}. For fixed $r\geq 0$ and large $n$, we put
\begin{equation}\label{eq:br}
    b_r=\prod_{h=1}^{m_n-r}\bigl(1-\theta^{1-q^h}\bigr)^{q^r}\in k.
\end{equation}
Then $b_r$ tends to $H^{q^r}$ and $v(b_r)=0$. Writing each factor as $(T_h-\theta)/T_h$ shows that $\theta^Mb_r\in A$. Raising \eqref{eq:H} to the power $q^r$, the remaining factors are $1-\theta^{q^r}\theta^{-q^{m_n+1+j}}=1-\theta^{q^r}(\theta^{-M})^{q^j}$ for $j\geq 0$. Hence, for every $b\geq 0$,
\begin{equation}\label{eq:periodtail}
    H^{bq^r}=b_r^b\sum_{l\geq 0}f_{b,l}(\theta)^{q^r}\,\theta^{-lM},
\end{equation}
where we used $f_{b,l}(\theta^{q^r})=f_{b,l}(\theta)^{q^r}$. The series converges, because by \eqref{eq:coeffdegree} its terms with $l\geq 1$ satisfy
\begin{equation}\label{eq:periodtailbound}
    v\bigl(f_{b,l}(\theta)^{q^r}\theta^{-lM}\bigr)\geq lM-q^rb\bigl(1+\log_ql\bigr).
\end{equation}

\subsection{A minimal relation}

Let $x_1,\ldots,x_t$ be as in Proposition~\ref{prop:period}, with normalized data as in Section~\ref{subsec:approximations}, and suppose that there is a nonzero polynomial
\begin{equation}\label{eq:Prel}
    P(\XX,Y)=\sum_{b=0}^{B}P_b(\XX)\,Y^b\in\overline{k}[\XX,Y]
    \qquad\text{with}\qquad
    P(\xx,H)=0.
\end{equation}
Among all such relations we choose one whose total degree $D$ in $\XX$ is minimal, and among those of degree $D$ one whose degree $B$ in $Y$ is minimal. Here $D=0$ is allowed. Since $x_1,\ldots,x_t$ are algebraically independent, we have $B\geq 1$. Let $I_+$ be the set of $b\in\{1,\ldots,B\}$ with $P_b\neq 0$, which contains $B$, and let $s=|I_+|$. For $b\in I_+$ we put $u_b=P_b(\xx)H^b$.

\begin{lemma}\label{lem:periodminimal}
    The following two statements hold.
    \begin{enumerate}
        \item If $c_\multi\in\overline{k}[Y]$ for $|\multi|<D$ satisfy $\sum_{|\multi|<D}c_\multi(H)\,\xx^\multi=0$, then every $c_\multi$ is the zero polynomial.
        \item The elements $u_b$ with $b\in I_+$ are linearly independent over $\overline{k}$.
    \end{enumerate}
\end{lemma}

\begin{proof}
    For the first statement, if some $c_\multi$ were nonzero, then $\sum_\multi c_\multi(Y)\XX^\multi$ would be a nonzero polynomial vanishing at $(\xx,H)$ with degree less than $D$ in $\XX$, which contradicts the choice of $D$. For the second statement, suppose that $\sum_{b\in I_+}a_bu_b=0$ with $a_b\in\overline{k}$ not all zero. Since $H\neq 0$, we may divide by $H$ and obtain $\sum_{b\in I_+}a_bP_b(\xx)H^{b-1}=0$. The polynomial $\sum_{b\in I_+}a_bP_b(\XX)Y^{b-1}$ is nonzero, because the powers of $Y$ are distinct. Its degree in $\XX$ is at most $D$ and its degree in $Y$ is less than $B$. This contradicts either the choice of $D$ or the choice of $B$.
\end{proof}

As in Section~\ref{sec:criterion}, we choose $K$ to contain the coefficients of $P$, and we multiply $P$ by a nonzero element of $A$ so that its coefficients lie in $\OB_K$. Let $\mathcal{A}$, $\OB$, its basis $\eta_1,\ldots,\eta_m$ and the multipliers $C_r$ be as in Section~\ref{subsec:expansion}, where $C_r=1$ if $D=0$.

\subsection{The cancellation matrix}

We fix an integer $L\geq 1$, to be chosen at the end of the proof. Let $\nu$ be the integer of Lemma~\ref{lem:periodcoeff} for the set $I_+$, and put $g=L+\lceil\log_qB\rceil+3$. By the upper bound in \eqref{eq:nu},
\begin{equation}\label{eq:gcondition}
    q^{g+1}>\nu.
\end{equation}
Let $\mu_0=O(L)$ be the integer of Lemma~\ref{lem:coef} for these values of $g$ and $L$. We consider the following rows, with columns indexed by $r$.
\begin{itemize}
    \item The period rows, indexed by $b\in I_+$ and $1\leq i\leq L$, with entries
    \begin{equation}\label{eq:perrows}
        C_r\,P_b^{(r)}(\XX_r)\,b_r^b\,\theta^{iq^r}.
    \end{equation}
    \item The target row, with entries
    \begin{equation}\label{eq:target}
        V_r=C_r\sum_{b\in I_+}P_b^{(r)}(\XX_r)\,b_r^b\,f_{b,\nu}(\theta)^{q^r}.
    \end{equation}
    \item The exponential rows, indexed by $W\in\Gamma_g$, $|\multi|<D$, $0\leq b\leq B$, $0\leq\mu\leq\mu_0$ and $1\leq l\leq m$, with entries
    \begin{equation}\label{eq:exprows}
        K_{W,r}(n)\,\XX_r^\multi\,b_r^b\,(\theta^\mu\eta_l)^{q^r}.
    \end{equation}
\end{itemize}
If $D=0$ there are no exponential rows. Let $d+1$ be the total number of rows, and index the columns by $0\leq r\leq d$, so that we obtain a square matrix $M_n$. By the remark at the end of Section~\ref{sec:matrix},
\begin{equation}\label{eq:perioddim}
    d+1=sL+1+|\Gamma_g|\binom{t+D-1}{t}(B+1)\,m(\mu_0+1)=O\bigl(L^{D+1}\bigr),
\end{equation}
where we used $g=O(L)$ and $\mu_0=O(L)$. The implied constant depends on the relation and the kernels, but not on $L$ or $n$.

We give the period rows and the target row the weight zero, and the exponential rows the weight $W\geq q$. We check the hypotheses of Lemma~\ref{lem:matrix}. By \eqref{eq:Climit}, Lemma~\ref{lem:tailbound} and the convergence of $b_r$, the entries \eqref{eq:perrows} and \eqref{eq:target} converge to the $q^r$-th powers of
\begin{equation}\label{eq:perlimits}
    \beta^{Dg}\,u_b\,\theta^i
    \qquad\text{and}\qquad
    \beta^{Dg}\sum_{b\in I_+}u_b\,f_{b,\nu}(\theta),
\end{equation}
respectively. These elements are linearly independent over $\Fq$. Indeed, consider a relation over $\Fq$ with coefficient $\eps$ for the target element and $\eps_{b,i}$ for the period elements. Dividing by $\beta^{Dg}$ and grouping by $b$, we obtain $\sum_{b\in I_+}u_b\bigl(\sum_i\eps_{b,i}\theta^i+\eps f_{b,\nu}(\theta)\bigr)=0$, so by Lemma~\ref{lem:periodminimal} every coefficient $\sum_i\eps_{b,i}\theta^i+\eps f_{b,\nu}(\theta)$ vanishes. If $\eps\neq 0$, then every $f_{b,\nu}$ with $b\in I_+$ would be a polynomial of degree at most $L$, because $\theta$ is transcendental over $\Fq$. This contradicts the definition of $\nu$. Hence $\eps=0$, and then all $\eps_{b,i}=0$ because the powers $\theta^i$ are distinct.

For an exponential row of weight $W$, we have by \eqref{eq:KWlimit}
\begin{equation*}
    \theta^{-rWq^n}K_{W,r}(n)\,\XX_r^\multi\,b_r^b\,(\theta^\mu\eta_l)^{q^r}\longrightarrow\bigl(\xx^\multi H^b\theta^\mu\eta_l\bigr)^{q^r}.
\end{equation*}
These limits are linearly independent over $\Fq$ within each block. Indeed, a relation over $\Fq$ can be grouped according to $\multi$, and the coefficient of $\xx^\multi$ is then $c_\multi(H)$ for the polynomial $c_\multi(Y)=\sum_{b,\mu,l}\eps_{\multi,b,\mu,l}\,\theta^\mu\eta_l\,Y^b$. By the first part of Lemma~\ref{lem:periodminimal}, each $c_\multi$ is the zero polynomial, so $\sum_{\mu,l}\eps_{\multi,b,\mu,l}\theta^\mu\eta_l=0$ for all $\multi$ and $b$, and all coefficients vanish because $\eta_1,\ldots,\eta_m$ is a basis of $\OB$ over $A$.

Lemma~\ref{lem:matrix} therefore applies to $M_n$, and its normalizing exponent satisfies $C_n^*=O_L(q^n)$. Let $c'=(c'_r)_{0\leq r\leq d}$ be the normalized cofactor vector of the target row. Then $c'$ annihilates all period and exponential rows, and
\begin{equation}\label{eq:periodcofactor}
    \sum_{r=0}^{d}c'_rV_r\longrightarrow\lambda\neq 0.
\end{equation}

\subsection{The auxiliary number}

We consider
\begin{equation}\label{eq:peraux}
    z_n=-\sum_{r=0}^{d}c'_r\,C_r\,P^{(r)}(\XX_r,b_r)\in K.
\end{equation}
Since $P^{(r)}(\xx^{q^r},H^{q^r})=P(\xx,H)^{q^r}=0$, the number $z_n$ is the sum of all error terms obtained by replacing $\xx^{q^r}$ by $\XX_r+\Delta_r$ and $H^{bq^r}$ by the expansion \eqref{eq:periodtail}. We split it as $z_n=U_{\mathrm{per}}+U_{\mathrm{exp}}$, where $U_{\mathrm{per}}$ contains the terms without exponential errors and $U_{\mathrm{exp}}$ the terms with at least one exponential error:
\begin{align}
    U_{\mathrm{per}}&=\sum_{l\geq 1}\theta^{-lM}\sum_{r=0}^{d}c'_r\,C_r\sum_{b\in I_+}P_b^{(r)}(\XX_r)\,b_r^b\,f_{b,l}(\theta)^{q^r},\label{eq:Uper}\\
    U_{\mathrm{exp}}&=\sum_{r=0}^{d}c'_r\,C_r\sum_{b=0}^{B}b_r^b\sum_{l\geq 0}\theta^{-lM}f_{b,l}(\theta)^{q^r}\Bigl(P_b^{(r)}(\XX_r+\Delta_r)-P_b^{(r)}(\XX_r)\Bigr).\label{eq:Uexp}
\end{align}
In \eqref{eq:Uper} the term $b=0$ does not occur, since $f_{0,l}=0$ for $l\geq 1$, and the terms with $l=0$ cancel against $P^{(r)}(\XX_r,b_r)$.

\paragraph{The period part.}
For $1\leq l<\nu$, every $f_{b,l}$ with $b\in I_+$ has degree at most $L$ and vanishes at $0$. Hence $f_{b,l}(\theta)^{q^r}$ is an $\Fq$-linear combination of the elements $\theta^{iq^r}$ with $1\leq i\leq L$, with coefficients independent of $r$. The inner sum in \eqref{eq:Uper} is therefore a combination of period rows, which is annihilated by $c'$. For $l=\nu$, the inner sum is $\sum_rc'_rV_r$, which tends to $\lambda\neq 0$. So the term with $l=\nu$ has valuation $\nu M+O_L(1)$. By \eqref{eq:periodtailbound} and the boundedness of the other factors, the term with index $l>\nu$ has valuation at least $lM-O_L(1+\log_ql)$, and since $\nu$ is fixed this is larger than $\nu M+O_L(1)$ for all $l>\nu$ once $n$ is large. Therefore
\begin{equation}\label{eq:Uperval}
    v(U_{\mathrm{per}})=\nu M+O_L(1).
\end{equation}

\paragraph{The exponential part.}
We expand each $\Delta_r$ by \eqref{eq:tail}. Each resulting product contains between one and $D$ exponential errors. We consider three kinds of terms.

First, consider the terms in which all exponential errors are early and $l<\nu$. Fix $l<\nu$ and $b$ with $P_b\neq 0$. Then $f_{b,l}$ has degree at most $L$, by the definition of $\nu$ if $b\geq 1$ and because $f_{0,l}\in\{0,1\}$ if $b=0$. By Lemma~\ref{lem:coef} applied to $P_b$ and $f_{b,l}$, the sum of these terms is
\begin{equation*}
    \sum_{W\in\Gamma_g}D_n^{-W}\sum_{\multi,\mu,l'}a_{W,b,\multi,\mu,l'}(n)\sum_rc'_r\,K_{W,r}(n)\,\XX_r^\multi\,b_r^b\,(\theta^\mu\eta_{l'})^{q^r}.
\end{equation*}
Every inner sum over $r$ is the pairing of $c'$ with an exponential row, and is therefore zero. So all these terms cancel. Since $l<\nu$ ranges over a finite set, the constants in Lemma~\ref{lem:coef} can be chosen uniformly.

Second, consider the terms in which all exponential errors are early and $l\geq\nu$. Each exponential error has valuation at least $(n+1-c_d)q^{n+1}$ by \eqref{eq:tailbound}, and by \eqref{eq:periodtailbound} each period factor with $l\geq\nu$ has valuation at least $\nu M-O_L(1)$. All other factors are bounded. These terms therefore have valuation at least
\begin{equation*}
    \nu M+(n+1-c_d)q^{n+1}-O_L(1).
\end{equation*}

Third, consider the terms containing at least one late exponential error, with index at least $n+g+1$. For these we first sum the whole period expansion, so that the period factors become $H^{bq^r}$, of valuation zero. This is allowed because the condition on the exponential indices does not involve $l$. A late error has valuation at least $(n+g+1-c_d)q^{n+g+1}$, and the other factors are bounded, so these terms have valuation at least
\begin{equation*}
    (n+g+1-c_d)\,q^{n+g+1}-O_L(1).
\end{equation*}
By \eqref{eq:Mbound} and \eqref{eq:gcondition}, we have $\nu M\leq\nu nq^n<q^{g+1}nq^n$, and so this bound exceeds $\nu M$ by a quantity tending to infinity. Both remaining kinds of terms thus have valuation strictly larger than $v(U_{\mathrm{per}})$ for large $n$. As before, all sums converge by \eqref{eq:tailbound} and \eqref{eq:periodtailbound}, so the terms may be regrouped. We conclude that
\begin{equation}\label{eq:perval}
    z_n\neq 0
    \qquad\text{and}\qquad
    v(z_n)=\nu M+O_L(1)
\end{equation}
for all large $n$.

\subsection{The arithmetic contradiction}

Let $G_n$ be as in Lemma~\ref{lem:denom}. Every entry of $M_n$, and every $C_rP^{(r)}(\XX_r,b_r)$, lies in $\OB_K$ after multiplication by
\begin{equation*}
    B_n=G_n^D\,\theta^{BM+\Lambda_n}\in A.
\end{equation*}
Indeed, the degree in the approximants is at most $D$, the power of $b_r$ is at most $B$ and $\theta^Mb_r\in A$, and the denominator of $C_r$ divides $\theta^{\Lambda_n}$. The other factors, including the coefficients of $P$, the elements $\theta^\mu\eta_l$ and the values $f_{b,\nu}(\theta)$, are integral. Each cofactor has size $d$, so $J_n=B_n^{d+1}\theta^{C_n^*}$ satisfies $J_nz_n\in\OB_K$. By \eqref{eq:Gdegree} and \eqref{eq:Mbound}, $\deg_\theta G_n=nq^n+O(q^n)<qM+O(q^n)$, and therefore
\begin{equation}\label{eq:perdegree}
    \deg_\theta J_n\leq(d+1)(Dq+B)\,M+O_L(q^n).
\end{equation}
At every $k$-embedding of $K$, the approximants, the multipliers $C_r$, the elements $b_r$ and the normalized cofactors are bounded, so the conjugates of $z_n$ are bounded. Lemma~\ref{lem:norm} gives
\begin{equation}\label{eq:pernorm}
    \frac{v(z_n)}{M}\leq[K:k]\,(d+1)(Dq+B)+o(1),
\end{equation}
since $q^n/M<q/n$ tends to zero. On the other hand, \eqref{eq:perval} gives $v(z_n)/M=\nu+o(1)$.

By \eqref{eq:nu}, the integer $\nu$ is at least $q^{\lfloor L/B\rfloor}$, which grows exponentially in $L$, while $d$ grows polynomially in $L$ by \eqref{eq:perioddim}. All constants in this comparison depend only on the relation and the kernels, and in particular $[K:k]$ does not depend on $L$. We may therefore choose $L$ so large that
\begin{equation*}
    q^{\lfloor L/B\rfloor}>[K:k]\,(d+1)(Dq+B).
\end{equation*}
For this $L$, letting $n$ tend to infinity in the two estimates for $v(z_n)/M$ gives a contradiction. Hence no relation \eqref{eq:Prel} exists, and $x_1,\ldots,x_t,H$ are algebraically independent over $\overline{k}$. This proves Proposition~\ref{prop:period}, and with it Theorem~\ref{thm:period-independence}. \qed

\section{Applications}\label{sec:applications}
We now deduce the applications stated in the introduction from Theorems~\ref{thm:independence-criterion} and~\ref{thm:period-independence}. In each case the work consists in identifying the rational kernels of the values under consideration and in checking the linear independence of the associated sequences. Throughout, we use that the transcendence degree of a field generated over $k$ by finitely many elements of $\bbC_\infty$ does not change if $k$ is replaced by $\overline{k}$.

\subsection{Transcendence degrees}

\begin{proof}[Proof of Corollary~\ref{cor:trdeg}]
    By Theorem~\ref{thm:independence-criterion}, applied to subfamilies, a subfamily $(x_i)_{i\in I}$ is algebraically independent over $\overline{k}$ if and only if the sequences $(F_{i,r})_{i\in I,\ r\geq 0}$ are linearly independent modulo eventual equality. Hence $d$ is the largest size of an algebraically independent subfamily of $x_1,\ldots,x_t$, which is the transcendence degree of $\overline{k}(x_1,\ldots,x_t)$ over $\overline{k}$. If $I$ is a subfamily of size $d$ with this property, then every $x_i$ is algebraic over $\overline{k}(x_j:j\in I)$, and by Proposition~\ref{prop:period} the elements $x_j$ with $j\in I$ together with $H$ are algebraically independent. Since $\overline{k}(H)=\overline{k}(\widetilde{\pi})$, the transcendence degree of $\overline{k}(\widetilde{\pi},x_1,\ldots,x_t)$ is $d+1$. Finally, if $x_1,\ldots,x_t$ are algebraically dependent, then statement~(2) of Theorem~\ref{thm:independence-criterion} fails for the whole family, and the argument of Section~\ref{sec:criterion} produces the affine relation \eqref{eq:affine}.
\end{proof}

\begin{remark}[The case $\alpha_i=1$]
    When $\alpha_i=1$ for every $i$, statement~(2) of Theorem~\ref{thm:independence-criterion} asks for the linear independence over $\overline{k}$ of the rational functions $K_r(T)R_i^{(r)}(T)$, because a nonzero rational function cannot vanish at the infinitely many distinct points $T_h$. This condition has a natural interpretation in terms of skew polynomials. Let $\sigma$ be the automorphism $c\mapsto c^q$ of $\overline{k}$, and let $\overline{k}[\tau;\sigma]$ be the ring of polynomials in $\tau$ with the multiplication rule $\tau c=\sigma(c)\tau$. The map $R\mapsto(T-\theta)R^{(1)}$ is additive and $\sigma$-semilinear on $\overline{k}(T)$, so it makes $\overline{k}(T)$ into a left module over $\overline{k}[\tau;\sigma]$. By induction and \eqref{eq:Kcompose}, we have $\tau^rR=K_r(T)R^{(r)}(T)$. Therefore statement~(2) holds if and only if $R_1,\ldots,R_t$ are linearly independent over $\overline{k}[\tau;\sigma]$, that is, if $\sum_iA_i(\tau)R_i=0$ with skew polynomials $A_i$ implies that every $A_i$ is zero.
\end{remark}

\begin{remark}[Anderson generating functions]
    For $\alpha\in\overline{k}$, consider the Anderson generating function
    \begin{equation*}
        \omega_\alpha(t)=\sum_{h\geq 0}\frac{\alpha^{q^h}}{D_h\,(T_h-t)}
    \end{equation*}
    associated with the Carlitz exponential, see \cite{changpapanikolas2011,pellarin2017}. For $a\in\overline{k}$ different from all the $T_h$, the Hasse hyperderivative of order $s$ in $t$ at $t=a$ is
    \begin{equation*}
        \sum_{h\geq 0}\frac{\alpha^{q^h}}{D_h\,(T_h-a)^{s+1}},
    \end{equation*}
    which is a Carlitz factorial series value with rational kernel $(T-a)^{-s-1}$. Theorem~\ref{thm:period-independence} therefore shows that $\widetilde{\pi}$ is transcendental over the field generated over $\overline{k}$ by all these values, and Theorem~\ref{thm:independence-criterion} decides the algebraic independence of any finite collection of them.
\end{remark}

\subsection{Exponential values at algebraic arguments}

The following lemma reduces statement~(2) for several algebraic arguments to statements about rational functions.

\begin{lemma}\label{lem:alphas}
    Let $\alpha_1,\ldots,\alpha_t\in\overline{k}$ be linearly independent over $k$, and let $P_1,\ldots,P_t\in\overline{k}(T)$. If
    \begin{equation*}
        \sum_{i=1}^{t}\alpha_i^{q^h}P_i(T_h)=0
    \end{equation*}
    for every sufficiently large $h$, then $P_i=0$ for every $i$.
\end{lemma}

\begin{proof}
    Multiplying by a common denominator evaluated at $T_h$, which is nonzero for large $h$, we may assume that every $P_i$ is a polynomial, say $P_i=\sum_jc_{i,j}T^j$. The assumption becomes $\sum_{i,j}c_{i,j}(\alpha_i\theta^j)^{q^h}=0$ for all large $h$. The elements $\alpha_i\theta^j$ are linearly independent over $\Fq$, because a relation over $\Fq$ can be grouped by $i$ into a relation over $k$ between the $\alpha_i$. Taking as many consecutive values of $h$ as there are pairs $(i,j)$, we obtain a Moore matrix with consecutive Frobenius exponents, which is invertible by Section~\ref{sec:matrix}. Hence every $c_{i,j}$ is zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:exponential-values}]
    The values $e_C(\alpha_i)$ are the factorial series values $S_{\alpha_i}(1)$. Their sequences are $F_{i,r}(h)=\alpha_i^{q^h}K_r(T_h)$. Suppose that $\sum_{i,r}c_{i,r}F_{i,r}(h)=0$ for all large $h$, with $c_{i,r}\in\overline{k}$. By Lemma~\ref{lem:alphas} applied to $P_i=\sum_rc_{i,r}K_r$, every $P_i$ vanishes. Since $K_r$ is monic of degree $r$, the polynomials $K_r$ are linearly independent, and all $c_{i,r}$ are zero. By Theorem~\ref{thm:independence-criterion}, the values $e_C(\alpha_1),\ldots,e_C(\alpha_t)$ are algebraically independent, and Corollary~\ref{cor:trdeg} shows that adjoining $\widetilde{\pi}$ raises the transcendence degree to $t+1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:carlitz-e-pi}]
    This is the case $t=1$ and $\alpha_1=1$ of Theorem~\ref{thm:exponential-values}. It can also be read off directly from the two main theorems. For $\alpha=1$ and $R=1$, the sequences of Theorem~\ref{thm:independence-criterion} are $K_r(T_h)$, and a vanishing combination $\sum_rc_rK_r(T_h)$ would be a polynomial with infinitely many roots. Since the $K_r$ are monic of distinct degrees, all $c_r$ vanish, so $e_C(1)$ is transcendental. Theorem~\ref{thm:period-independence} then adjoins $\widetilde{\pi}$.
\end{proof}

\begin{remark}
    The argument is uniform in $q$. The constant field enters only through the Frobenius endomorphism and linear algebra over $\Fq$, and no multiplicative change of variables by two distinct nonzero constants is required. This is why the case $q=2$ needs no special treatment.
\end{remark}

\subsection{The Denis-Schanuel conjecture on \texorpdfstring{$\overline{k}+k\widetilde{\pi}$}{kbar + k pi}}

For $a\in A$, let $\phi_a\in A[X]$ be the Carlitz multiplication polynomial, characterized by $\phi_\theta(X)=\theta X+X^q$ and by the functional equation $e_C(az)=\phi_a(e_C(z))$ \cite{goss1996}. The functional equation for $a=\theta$ follows from the identity $D_h=(T_h-\theta)D_{h-1}^q$, and the general case follows by additivity and composition. The linear coefficient of $\phi_a$ is $a$, so $\phi_a\neq 0$ for $a\neq 0$.

\begin{proof}[Proof of Corollary~\ref{cor:mixed}]
    Let $c=a/b\in k$ with $a,b\in A$ and $b\neq 0$. Then $\phi_b(e_C(c\widetilde{\pi}))=e_C(a\widetilde{\pi})=0$, so $e_C(c\widetilde{\pi})$ is a root of the nonzero polynomial $\phi_b$ and is algebraic over $k$. Since $e_C$ is additive, $e_C(u_i)=e_C(\alpha_i)+e_C(c_i\widetilde{\pi})$ differs from $e_C(\alpha_i)$ by an element of $\overline{k}$.

    Choose among the $\alpha_i$ a basis $\beta_1,\ldots,\beta_r$ of their $k$-span. For each $i$ there are $b\in A\setminus\{0\}$ and $a_j\in A$ with $b\alpha_i=\sum_ja_j\beta_j$. Applying $e_C$ gives $\phi_b(e_C(\alpha_i))=\sum_j\phi_{a_j}(e_C(\beta_j))$, so $e_C(\alpha_i)$ is algebraic over $k(e_C(\beta_1),\ldots,e_C(\beta_r))$. By Theorem~\ref{thm:exponential-values}, the values $e_C(\beta_j)$ together with $\widetilde{\pi}$ are algebraically independent.

    If every $c_i$ vanishes, then all $u_i$ are algebraic and the field in question is algebraic over $k(e_C(\beta_1),\ldots,e_C(\beta_r))$, which has transcendence degree $r$. Otherwise, choose $i_0$ with $c_{i_0}\neq 0$. Over $\overline{k}$, the field generated by the $u_i$ and the $e_C(u_i)$ contains $\widetilde{\pi}=(u_{i_0}-\alpha_{i_0})/c_{i_0}$ and the values $e_C(\beta_j)$, and it is algebraic over $\overline{k}(\widetilde{\pi},e_C(\beta_1),\ldots,e_C(\beta_r))$. Its transcendence degree is therefore $r+1$. Finally, the $k$-span of the $u_i$ is contained in the span of the $\beta_j$, together with $\widetilde{\pi}$ in the second case. If the $u_i$ are linearly independent over $k$, then $t$ is at most $r$ in the first case and at most $r+1$ in the second, which proves the inequality \eqref{eq:denis-schanuel}.
\end{proof}

\subsection{Hyperderivatives of exponential values}

For $s\geq 0$, the Hasse hyperderivative $\partial_\theta^{[s]}$ on $k_\infty$ can also be described by a substitution. If $w$ is an indeterminate, the map
\begin{equation*}
    \Phi\colon k_\infty\to k_\infty[[w]],
    \qquad
    x\longmapsto\sum_{s\geq 0}\partial_\theta^{[s]}(x)\,w^s,
\end{equation*}
is the ring homomorphism obtained by substituting $\theta+w$ for $\theta$. On monomials this is the binomial formula of the introduction. Moreover $v(\partial_\theta^{[s]}x)\geq v(x)+s$, so each $\partial_\theta^{[s]}$ is continuous.

We define rational functions $R_s\in k(T)$ by
\begin{equation}\label{eq:Rs}
    R_s(T)=[w^s]\prod_{j=0}^{\infty}\left(1-\frac{w^{q^j}}{T-\theta^{q^j}}\right)^{-1}.
\end{equation}
Only the finitely many factors with $q^j\leq s$ contribute to the coefficient of $w^s$, so $R_s$ is indeed a rational function. For example, $R_0=1$ and $R_1=(T-\theta)^{-1}$, and for $q=2$
\begin{equation*}
    R_2(T)=\frac{1}{(T-\theta)^2}+\frac{1}{T-\theta^2}.
\end{equation*}

\begin{lemma}\label{lem:derividentity}
    Let $s\geq 0$. For every $h$ with $q^h>s$,
    \begin{equation}\label{eq:derividentity}
        \partial_\theta^{[s]}\bigl(D_h^{-1}\bigr)=\frac{R_s(T_h)}{D_h}.
    \end{equation}
    Consequently $e_C^{[s]}(\alpha)-S_\alpha(R_s)\in\overline{k}$ for every $\alpha\in\overline{k}$.
\end{lemma}

\begin{proof}
    Since $(\theta+w)^{q^j}=\theta^{q^j}+w^{q^j}$, applying $\Phi$ to \eqref{eq:Dprod} gives
    \begin{equation*}
        \Phi\bigl(D_h^{-1}\bigr)=D_h^{-1}\prod_{j=0}^{h-1}\left(1+\frac{w^{q^h}-w^{q^j}}{T_h-\theta^{q^j}}\right)^{-1}.
    \end{equation*}
    If $q^h>s$, the terms $w^{q^h}$ do not contribute to the coefficient of $w^s$, and neither do the factors of \eqref{eq:Rs} with $j\geq h$, since they only contribute their constant term. Hence the coefficient of $w^s$ is $R_s(T_h)/D_h$. The two series defining $e_C^{[s]}(\alpha)$ and $S_\alpha(R_s)$ therefore have the same terms for $q^h>s$, and they differ by finitely many elements of $\overline{k}$.
\end{proof}

The poles of $R_s$ can be read off from \eqref{eq:Rs}. For $s\geq 1$, the function $R_s$ has a pole of order exactly $s$ at $T=\theta$. Indeed, the term obtained by taking $w^s/(T-\theta)^s$ from the factor $j=0$ and the constant term from all other factors has coefficient $1$, and every other contribution to the coefficient of $w^s$ has a smaller pole order at $\theta$, since part of the degree in $w$ is supplied by another factor. Similarly, at $T=\theta^{q^j}$ with $j\geq 1$ the pole order is at most $\lfloor s/q^j\rfloor$, since a pole of order $e$ from the factor $j$ uses $eq^j$ of the degree in $w$. There are no other poles. Applying the Frobenius twist replaces $\theta^{q^j}$ by $\theta^{q^{j+r}}$, so $R_s^{(r)}$ has a pole of order exactly $s$ at $\theta^{q^r}$ and poles of order at most $\lfloor s/q^j\rfloor$ at $\theta^{q^{r+j}}$ for $j\geq 1$.

\begin{lemma}\label{lem:derivind}
    The family of rational functions $\bigl(K_r(T)R_s^{(r)}(T)\bigr)_{r,s\geq 0}$ is linearly independent over $\overline{k}$.
\end{lemma}

\begin{proof}
    Suppose that $\sum_{s,r}c_{s,r}K_rR_s^{(r)}=0$ is a nontrivial finite relation over $\overline{k}$. If it involves only $s=0$, it is a relation between the polynomials $K_r$, which have distinct degrees, and this is impossible. Otherwise, let $s\geq 1$ be maximal with $c_{s,r}\neq 0$ for some $r$, and fix such an $r$. At the point $\theta^{q^r}$, the function $R_s^{(r)}$ has a pole of order exactly $s$, and multiplication by $K_r$ does not change this, because the roots of $K_r$ are the $\theta^{q^j}$ with $j<r$. We show that every other term has a smaller pole order at this point. A term with $r'<r$ has pole order at most $\lfloor s'/q^{r-r'}\rfloor<s$, since $s'\leq s$. A term with $r'>r$ is regular at $\theta^{q^r}$, because all poles of $R_{s'}^{(r')}$ lie at $\theta^{q^j}$ with $j\geq r'$. A term with $r'=r$ and $s'<s$ has pole order at most $s'<s$. Multiplication by a polynomial cannot increase a pole order. Hence the pole of order $s$ cannot cancel, which is a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:general-hyperderivatives}]
    By Lemma~\ref{lem:derividentity}, it suffices to consider the factorial series values $S_{\alpha_i}(R_s)$ with $1\leq i\leq t$ and $0\leq s\leq N$. Their sequences are $\alpha_i^{q^h}K_r(T_h)R_s^{(r)}(T_h)$. A relation between these sequences with coefficients $c_{i,s,r}\in\overline{k}$ that holds for all large $h$ has the form
    \begin{equation*}
        \sum_{i=1}^{t}\alpha_i^{q^h}\sum_{s=0}^{N}\sum_{r\geq 0}c_{i,s,r}\,K_r(T_h)R_s^{(r)}(T_h)=0.
    \end{equation*}
    By Lemma~\ref{lem:alphas}, the inner rational function vanishes for every $i$, and by Lemma~\ref{lem:derivind} all coefficients $c_{i,s,r}$ vanish. Theorem~\ref{thm:independence-criterion} shows that the $t(N+1)$ values are algebraically independent, and Corollary~\ref{cor:trdeg} shows that adjoining $\widetilde{\pi}$ raises the transcendence degree by one.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:e-hyperderivatives}]
    Take $t=1$ and $\alpha_1=1$ in Theorem~\ref{thm:general-hyperderivatives}. Since $\partial_\theta^{[s]}$ is continuous on $k_\infty$, we have $\partial_\theta^{[s]}e_C(1)=\sum_h\partial_\theta^{[s]}(D_h^{-1})=e_C^{[s]}(1)$, and the transcendence degree is $1+(N+1)=N+2$.
\end{proof}

\subsection{Total hyperderivatives at separable arguments}

Let $\alpha\in\overline{k}$ be separable over $k$, and let $L=k_\infty(\alpha)\subseteq\bbC_\infty$. This is a finite extension of $k_\infty$, so it is complete and contains $e_C(\alpha)$.

\begin{lemma}\label{lem:hasse-extension}
    The homomorphism $\Phi$ extends uniquely to a ring homomorphism $\Phi_L\colon L\to L[[w]]$ such that $\Phi_L(\alpha)\equiv\alpha$ modulo $w$. The coefficient of $w^s$ in $\Phi_L(\alpha)$ lies in $k(\alpha)$ for every $s$, and the map $x\mapsto[w^s]\Phi_L(x)$ is continuous on $L$ for every $s$.
\end{lemma}

\begin{proof}
    Let $f\in k[X]$ be the minimal polynomial of $\alpha$ over $k$, and let $f^\Phi$ be the polynomial obtained by applying $\Phi$ to its coefficients. Since $\alpha$ is separable, $f'(\alpha)\neq 0$. By Hensel's lemma in the complete ring $k(\alpha)[[w]]$, there is a unique $y\in k(\alpha)[[w]]$ with $y\equiv\alpha$ modulo $w$ and $f^\Phi(y)=0$. Let $g$ be the minimal polynomial of $\alpha$ over $k_\infty$ and write $f=g\,g_1$. Since $\alpha$ is a simple root of $f$, we have $g_1(\alpha)\neq 0$, so $g_1^\Phi(y)$ is a unit of $L[[w]]$ and therefore $g^\Phi(y)=0$. Hence $\Phi$ extends to $L=k_\infty[X]/(g)$ by sending $\alpha$ to $y$. Any extension sends $\alpha$ to a root of $g^\Phi$ congruent to $\alpha$ modulo $w$, and since $\alpha$ is a simple root of $g$, Hensel's lemma shows that this root is $y$. This proves uniqueness. For continuity, write $x=\sum_{i<e}c_i\alpha^i$ with $c_i\in k_\infty$. Then $[w^s]\Phi_L(x)=\sum_i\sum_{a+b=s}\partial_\theta^{[a]}(c_i)\,[w^b]y^i$. The coordinates $c_i$ depend continuously on $x$, because all norms on a finite-dimensional vector space over the complete field $k_\infty$ are equivalent, and each $\partial_\theta^{[a]}$ is continuous.
\end{proof}

By uniqueness, $\partial_\theta^{[s]}(x)=[w^s]\Phi_L(x)$ is a well-defined extension of the Hasse hyperderivatives to $L$, and these are the total hyperderivatives appearing in Corollary~\ref{cor:total-hyperderivatives}.

\begin{proof}[Proof of Corollary~\ref{cor:total-hyperderivatives}]
    Let $y=\Phi_L(\alpha)$. By continuity,
    \begin{equation*}
        \partial_\theta^{[s]}\bigl(e_C(\alpha)\bigr)
        =\sum_{h\geq 0}[w^s]\Phi_L\Bigl(\frac{\alpha^{q^h}}{D_h}\Bigr)
        =\sum_{h\geq 0}\ \sum_{a+b=s}[w^a]\bigl(y^{q^h}\bigr)\,\partial_\theta^{[b]}\bigl(D_h^{-1}\bigr).
    \end{equation*}
    In characteristic $p$, the series $y^{q^h}$ only contains powers of $w$ divisible by $q^h$, and its constant term is $\alpha^{q^h}$. Hence, for $q^h>s$, the only contribution comes from $a=0$, and the term equals $\alpha^{q^h}\partial_\theta^{[s]}(D_h^{-1})$, which is the corresponding term of $e_C^{[s]}(\alpha)$. The difference $\partial_\theta^{[s]}(e_C(\alpha))-e_C^{[s]}(\alpha)$ is therefore a finite sum of products of coefficients of powers of $y$, which lie in $k(\alpha)$, and elements of $k$. It is algebraic over $k$. Applying this to each $\alpha_i$, the corollary follows from Theorem~\ref{thm:general-hyperderivatives}.
\end{proof}

\section{Concluding remarks}\label{sec:concluding}
The proofs separate two aspects of the algebraic independence problem for Carlitz factorial series. The first concerns relations among the series values themselves, and Theorem~\ref{thm:independence-criterion} shows that such a relation exists only if the associated sequences satisfy a linear relation. As Corollary~\ref{cor:trdeg} makes explicit, every algebraic relation then comes from an affine relation among the Frobenius powers of the values. The second aspect concerns the Carlitz period, and Theorem~\ref{thm:period-independence} shows that the period always contributes one additional transcendence degree.

Both conclusions rest on the same growth property of the Carlitz factorials. Shifting the truncation index from $n$ to $n+g$ multiplies the valuation of the approximation error by a factor of about $q^g$, whereas the weighted determinant of Lemma~\ref{lem:matrix} and the carrying identity of Lemma~\ref{lem:carry} keep the number of equations needed for the cancellation polynomial in $g$. The comparison between this exponential gain and this polynomial cost is what produces the contradiction in both proofs. The arithmetic input is the elementary estimate of Lemma~\ref{lem:norm}, in the spirit of the method of Wade \cite{wade1941}. The method is therefore quite different from the approach of Anderson, Brownawell and Papanikolas \cite{abp2004,papanikolas2008}, which reduces algebraic independence of periods to the computation of a motivic Galois group. Our method treats exponential values and arbitrary rational kernels uniformly in $q$, while the motivic methods reach periods, logarithms and zeta values, which lie outside the class of Carlitz factorial series. It would be interesting to know whether Carlitz factorial series values admit an interpretation in terms of $t$-motives, which might connect the two approaches.

The applications establish the Denis-Schanuel conjecture on the $k$-vector space $\overline{k}+k\widetilde{\pi}$, together with its derivative strengthening at algebraic arguments. They do not address the conjecture for general arguments in $\bbC_\infty$, where the values $e_C(u)$ are no longer Carlitz factorial series values. Another natural question is whether Theorem~\ref{thm:period-independence} extends from the period to its hyperderivatives. Maurischat proved that the Carlitz period and all its hyperderivatives are algebraically independent \cite{maurischat2022}, and it would be interesting to know whether this family remains algebraically independent from the field $\mathcal{E}$ of all Carlitz factorial series values. Answering this question with the present method would require a control of the product expansions of the hyperderivatives of $H$ similar to Lemma~\ref{lem:periodcoeff}.

\section{Formal verification}\label{sec:formal}
All the results of this paper have been formalized in the Lean~4 proof assistant \cite{demoura2021lean4}, using the Mathlib library \cite{mathlib2020}. The Lean source is available on \href{https://github.com/atodorov284/carlitz-independence}{GitHub} and archived on Zenodo~\cite{carlitzindependence}. It is written for Lean version 4.36.0 and Mathlib commit \texttt{fc4f59e}, and it consists of about 180 files. It contains no unproved statements, and the main theorems depend only on the three standard axioms of Lean, namely propositional extensionality, the axiom of choice and the soundness of quotients. In this section we describe how the objects of the paper are represented and how the formal statements relate to the theorems above. The use of AI tools in this work is described in the Declarations at the end of the paper.

\subsection{The ambient field}

Let $\mathbb{F}$ be a finite field with $q$ elements. In the formalization, $A$ is the polynomial ring $\mathbb{F}[\theta]$ and $k$ is its field of fractions. The completion $k_\infty$ is modelled as the field of Laurent series $\mathbb{F}((u))$ in the variable $u=\theta^{-1}$, with the corresponding valuation. In place of $\bbC_\infty$, the theorems are stated in an algebraic closure $\Omega$ of $k_\infty$, equipped with the spectral norm extending the absolute value of $k_\infty$, and $\overline{k}$ is the algebraic closure of $k$ inside $\Omega$.

This choice does not change the content of the theorems. The field $\Omega$ embeds isometrically into $\bbC_\infty$, which is the completion of an algebraic closure of $k_\infty$. Every value considered in this paper lies in a finite extension $k_\infty(\alpha)$ of $k_\infty$, with $\alpha$ algebraic over $k$. Such an extension is complete, so the series defining Carlitz factorial series values, the exponential values and their hyperderivatives converge in $\Omega$ to the same elements as in $\bbC_\infty$. In the formal statements, the value of a series is characterized by the property that the series converges to it. Finally, all our statements concern transcendence degrees and algebraic independence over $k$ or $\overline{k}$, which are preserved by the embedding of $\Omega$ into $\bbC_\infty$.

The Carlitz period is represented by $\widetilde{\pi}=\theta\rho/H$, where $\rho\in\Omega$ satisfies $\rho^{q-1}=-\theta$ and $H$ is the product \eqref{eq:H}. The formalization proves that $e_C(\widetilde{\pi})=0$ and that the kernel of $e_C$ on $\Omega$ is $A\widetilde{\pi}$, so the period is not taken as an assumption. Hasse hyperderivatives are defined on $k_\infty$ by the binomial formula of the introduction, and the extension to $k_\infty(\alpha)$ for separable $\alpha$ is constructed as in Lemma~\ref{lem:hasse-extension}.

\subsection{Checking the statements}

A formal proof is only as reliable as the formal statement it proves, and the definitions behind a statement can be long. To make the statements easy to check, the repository contains a file \texttt{Challenge.lean} that states the main theorems using only Mathlib. It restates every definition they use, including the field $\Omega$, the Carlitz factorials, the factorial series values, the Carlitz period and the Hasse hyperderivatives, while their proofs are omitted. The tool \texttt{lake comparator} then checks that the formal development proves exactly these statements, with the same definitions. This check replays the proofs in the Lean kernel and in two independent implementations of the type checker. A reader who wishes to verify that the formal theorems are the theorems of this paper therefore only needs to read \texttt{Challenge.lean}.

The formalization is registered in the Palomar registry of machine-checked Lean formalizations as entry \texttt{PALOMAR-2026-12-05-000044}, version~2 \cite{palomar2026carlitz}. The registry checked the proofs and the comparison with \texttt{Challenge.lean} at the pinned commit \texttt{a0cae76} of the repository and preserves an archived copy of the source at that commit.

\subsection{Correspondence with the paper}

The formal proofs follow the arguments of Sections~\ref{sec:prelim} to~\ref{sec:applications}. Table~\ref{tab:lean} lists the formal statements corresponding to the results of the introduction. Theorem~\ref{thm:carlitz-e-pi} has three formal proofs. The first is a direct argument for $e_C(1)$ and $\widetilde{\pi}$ by simultaneous cancellation, the second goes through Theorem~\ref{thm:exponential-values}, and the third deduces it from Theorems~\ref{thm:independence-criterion} and~\ref{thm:period-independence} as in Section~\ref{sec:applications}.

\begin{table}[!ht]
    \caption{Formal statements of the main results. All names are in the namespace \texttt{Carlitz}.}\label{tab:lean}
    \begin{tabular}{@{}ll@{}}
        \toprule
        Result & Lean declaration\\
        \midrule
        Theorem~\ref{thm:independence-criterion} & \texttt{theorem\_1\_1\_general}\\
        Theorem~\ref{thm:period-independence} & \texttt{theorem\_1\_2}, \texttt{trdeg\_period\_eq\_succ}\\
        Theorem~\ref{thm:carlitz-e-pi} & \texttt{algebraicIndependent\_expOne\_fundamentalPeriod}\\
        Theorem~\ref{thm:exponential-values} & \texttt{trdeg\_period\_exp}\\
        Theorem~\ref{thm:general-hyperderivatives} & \texttt{trdeg\_period\_hyperderivatives}\\
        Corollary~\ref{cor:e-hyperderivatives} & \texttt{corollary16\_fundamentalPeriod}\\
        Corollary~\ref{cor:trdeg} & \texttt{trdeg\_eq\_of\_maximal\_kIndepBar}$\Omega$, \texttt{exists\_affine\_relation}$\Omega$\\
        Corollary~\ref{cor:mixed} & \texttt{corollary64\_carlitzPeriod}\\
        Corollary~\ref{cor:total-hyperderivatives} & \texttt{algebraicIndependent\_totalHypExp\_H}, \texttt{hasseExt\_unique}\\
        $\ker e_C=A\widetilde{\pi}$ & \texttt{carlitzPeriod}$\Omega$\texttt{\_ker}\\
        \bottomrule
    \end{tabular}
\end{table}
\FloatBarrier

\section*{Declarations}
\enlargethispage{\baselineskip}
Generative AI tools were used throughout the development of this work. The initial proof idea was obtained together with ChatGPT (GPT-6.2 Sol), and the mathematical arguments and abstractions were subsequently developed by the author with its assistance. The formalization in Lean 4 was carried out predominantly by AI agents using Claude Opus 5.5, OpenAI Codex (Sol and Luna), DeepSeek V4 Flash and Seaglass through OpenCode.

The mathematical arguments and the correspondence between the statements in the manuscript in natural language and their formal Lean counterparts were assessed independently on multiple occasions using Claude Opus 5.5 and GPT-6.2 Sol. The formal proofs were checked by the Lean kernel, independently checked using Claude Opus 5.5 and subsequently verified and registered in the Palomar registry.

The manuscript was prepared by the author with the assistance of GPT-6.2 Sol and Claude Opus 5.5. The author reviewed and revised the manuscript and assumes full responsibility for its content.

\bibliographystyle{plainnat}
\bibliography{refs}

\end{document}